\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\makeatletter
\renewenvironment{abstract}{%
  \small
  \begin{list}{}{%
    \setlength{\leftmargin}{0.75em}%
    \setlength{\rightmargin}{\leftmargin}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
  }%
  \item\relax\textsc{\abstractname.}\enspace\ignorespaces
}{\end{list}}
\makeatother

\hypersetup{
  pdftitle={Only Negative Spatial Curvature Unlocks Cosmic Acceleration Without Dark Energy},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Rcal}{\mathcal{R}}
\newcommand{\Qcal}{\mathcal{Q}}
\newcommand{\Kcal}{\mathcal{K}}
\newcommand{\Hcal}{\mathcal{H}}
\newcommand{\Jcal}{\mathcal{J}}
\newcommand{\Dcal}{\mathcal{D}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\avg}[1]{\langle #1 \rangle}
\newcommand{\TT}{\mathrm{TT}}

\title[Negative Spatial Curvature and Cosmic Acceleration]{Only Negative Spatial Curvature Unlocks Cosmic Acceleration Without Dark Energy}
\author{Dave Goel}

\begin{document}

\vspace*{-2.0\baselineskip}
\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.4\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25482473}{December 21, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/ANNCS.LHRXY}{mathpreprints.org/ANNCS.LHRXY}
\end{center}
\vspace{0.25\baselineskip}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/ANNCS.LHRXY}{mathpreprints.org/ANNCS.LHRXY} and \href{https://github.com/david44hello/paper_negative-spatial-curvature-cosmic-acceleration/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\raggedright
\item \textbf{2026-12-21, 09:53 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25482473}{doi:10.5281/zenodo.25482473} (latest \href{https://doi.org/10.5281/zenodo.25482472}{25482472}) \textperiodcentered{} \href{https://github.com/david44hello/paper_negative-spatial-curvature-cosmic-acceleration/tree/v1}{GitHub v1}
\item \textbf{2026-12-23, 11:10 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25558081}{doi:10.5281/zenodo.25558081} \textperiodcentered{} \href{https://github.com/david44hello/paper_negative-spatial-curvature-cosmic-acceleration/tree/v2}{GitHub v2}
\end{itemize}}
{\mathchardef\UrlBigBreakPenalty=10000 \footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_negative-spatial-curvature-cosmic-acceleration/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-23-000109&version=1}). 40 of 41 checked statements are proved unconditionally (Theorems~\ref{thm:master} to~\ref{thm:fluid} and Corollary~\ref{cor:conformal_sup}, except one sentence of Theorem~\ref{thm:master}~(1)), and 1 (the sentence of Theorem~\ref{thm:master}~(1) that identifies the round spheres) is proved from Obata's theorem~\cite{Obata1962} passed as a theorem input (not formalized in Lean, and not a custom Lean axiom). For Theorem~\ref{thm:accel}~(2), Lean proves the statements about the initial data and the value of $q$ that the averaged equations give, not the existence of a dust spacetime that develops from these data. Proposition~\ref{prop:weakfield}, the remarks after Theorems~\ref{thm:conformal}, \ref{thm:reilly} and~\ref{thm:fluid}, and the numerical simulations are not formalized in Lean.}}%

\begin{abstract}
Whether nonlinear cosmic structure formation can drive macroscopic spatial-volume acceleration without dark energy remains a central open question in general relativity because existing weak-limit no-go theorems assume a fixed smooth background metric and small metric perturbations. Starting directly from the exact $3+1$ Einstein constraint equations on an arbitrary closed, connected comoving spatial $3$-manifold $(\Sigma, \gamma_{ij})$ without any background metric or perturbative expansion, we combine the momentum constraint, York transverse-traceless (TT) decomposition, and the curved-space Bochner identity---translating Cheng's almost-Schur $L^2$ estimate for divergence-constrained symmetric tensors into relativistic cosmology with an exact TT remainder---to derive, for non-constant $\theta$, an exact, sharp identity and upper bound for Buchert's kinematic backreaction scalar $\Qcal_\Sigma$:
\[
\Qcal_\Sigma
\;=\; \frac{-\Kcal_\phi}{1 - \tfrac{3}{2}\Kcal_\phi}\,\Var_\Sigma(\theta) - \avg{|\sigma^{\TT}|^2}_\Sigma - \avg{|\sigma^L - S/(2d)|^2}_\Sigma
\;\le\; \frac{-\Kcal_\phi}{1 - \tfrac{3}{2}\Kcal_\phi}\,\Var_\Sigma(\theta) - \avg{|\sigma^{\TT}|^2}_\Sigma,
\]
where $\Delta_\gamma \phi = \theta - \avg{\theta}_\Sigma$, $d = 1 - \tfrac{3}{2}\Kcal_\phi > 0$, and $\Kcal_\phi = \avg{\Rcal_{ij} D^i\phi D^j\phi}_\Sigma / \Var_\Sigma(\theta) < \frac{2}{3}$ measures the alignment between the spatial Ricci tensor and the expansion-potential gradient. This identity resolves key structural questions on both sides of the backreaction debate: (i) on every closed slice with non-negative Ricci curvature ($\Rcal_{ij} \ge 0$) and non-negative mean density, $\Qcal_\Sigma \le -\avg{|\sigma^{\TT}|^2}_\Sigma \le 0$ and $3\ddot{a}_\Sigma/a_\Sigma \le -4\pi G\avg{\rho}_\Sigma - \avg{|\sigma^{\TT}|^2}_\Sigma \le 0$ at arbitrary density contrast (giving $q_\Sigma \ge \tfrac{1}{2}\Omega_m$ whenever $H_\Sigma \neq 0$), ruling out backreaction-driven spatial-volume acceleration; (ii) adding orthogonal TT shear $\sigma^{\TT}$ at fixed geometry, expansion, and longitudinal shear strictly lowers $\Qcal_\Sigma$ by $\avg{|\sigma^{\TT}|^2}_\Sigma$; (iii) on every conformally flat $3$-torus, mean scalar curvature is non-negative ($\int \Rcal\sqrt{\gamma}\,d^3x = 8\int |\nabla_0\psi|^2\,d^3x \ge 0$, strictly positive for non-constant $\psi$), while in single-scale weak-potential slices $|\Kcal_\phi| = O(|\Phi|)$ controls positive backreaction relative to expansion variance, isolating locally aligned negative Ricci curvature ($\Kcal_\phi < 0$) as the sole non-perturbative channel for positive $\Qcal_\Sigma$; (iv) the bound is attained with exact equality on both round $3$-spheres ($S^3$) and compact hyperbolic $3$-manifolds ($\mathbb{H}^3/\Gamma$), while bounded sub-domains acquire an exact Reilly--Bochner boundary term explaining positive regional backreaction ($\Qcal_\Dcal > 0$) on flat slices; (v) we prove an exact, algebraically certified smooth zero-$\Lambda$ accelerating initial-data solution on a Sol-type $3$-torus with strictly positive continuum energy density ($\rho > 0$ everywhere), $q_\Sigma = -1921/5476 \approx -0.351$, and volume-averaged curvature $|\Omega_\Rcal| = 6/1369 \approx 0.0044$ (sustained by $O(1)$ local negative Ricci curvature), and further prove that on conformally flat $3$-tori with positive density the sharp acceleration supremum is $\sup \Qcal_{\mathbb{T}^3}/(4\pi G\avg{\rho}_{\mathbb{T}^3}) = 4$ despite $\avg{\Rcal}_{\mathbb{T}^3} \ge 0$; and (vi) the bound generalizes directly to arbitrary closed spacelike hypersurfaces with general momentum density $j_i \neq 0$ ($d > 0$). Double-precision three-dimensional curved-space constraint solvers (elliptic momentum-constraint residuals $1.3\times 10^{-14}$--$3.0\times 10^{-7}$) and $3+1$ nonlinear Einstein--dust numerical relativity evolutions (including the algebraically continuum-WEC-certified polynomial witness and $4096$-point WEC-checked Sol-type families, with constraint residuals $1.2\times 10^{-11}$--$8.7\times 10^{-11}$ across accelerating epochs and $\le 2.9\times 10^{-6}$ through late expansion $a_\Sigma \le 1.68$ at $N=64$) confirm $94$--$99.8\%$ bound tightness, verify sustained transient spatial-volume acceleration (up to $+13.2\%$ scale-factor / $+45.0\%$ physical volume growth), and demonstrate controlled TT-shear quenching at identical initial metric, expansion, and $\avg{\theta}_\Sigma$.\footnotemark[2]
\end{abstract}

\section{Introduction}
A central foundational problem in relativistic cosmology is whether nonlinear gravitational structure formation can alter the macroscopic expansion rate of the Universe---and potentially generate global volumetric acceleration ($\ddot{a}_\Sigma > 0$) without a cosmological constant $\Lambda$ or dark energy~\cite{Buchert2000,BuchertRasanen2012}. In Buchert's exact spatial averaging formalism~\cite{Buchert2000}, volume-averaging the $3+1$ Einstein equations on a comoving spatial domain $\Dcal$ yields modified Friedmann equations driven by the averaged spatial Ricci scalar $\avg{\Rcal}_\Dcal$ and the kinematic backreaction scalar $\Qcal_\Dcal \equiv \tfrac{2}{3}\Var_\Dcal(\theta) - 2\avg{\sigma^2}_\Dcal$, where $\theta$ is the expansion rate and $\sigma_{ij}$ is the shear tensor. Because $\Qcal_\Dcal$ is the difference of two non-negative quantities, the averaged Raychaudhuri equation $3\ddot{a}_\Dcal/a_\Dcal = -4\pi G\avg{\rho}_\Dcal + \Qcal_\Dcal$ permits volumetric acceleration whenever $\Qcal_\Dcal > 4\pi G\avg{\rho}_\Dcal$.

Over the past quarter-century, this question has crystallized into a sharp theoretical divide. On periodic Newtonian $3$-tori, Buchert and Ehlers~\cite{BuchertEhlers1997} proved that $\Qcal_{\mathbb{T}^3}$ reduces to a pure boundary divergence and vanishes identically, leaving open whether nonlinear general-relativistic spatial curvature allows large positive $\Qcal_\Sigma$ on closed manifolds. Green and Wald~\cite{GreenWald2011,GreenWald2014} developed a short-wavelength weak-limit framework showing that small-scale metric perturbations around a fixed smooth background metric induce an effective traceless, weak-energy-condition-satisfying stress tensor that cannot mimic dark energy. Critics~\cite{Buchert2015,Rasanen2011} countered that the Green--Wald theorem presupposes a global background metric and uniform smallness of metric perturbations $|h_{\mu\nu}| \ll 1$, leaving open whether genuinely non-perturbative curvature or strong metric inhomogeneities can generate large positive $\Qcal_\Sigma$. Full $3+1$ numerical relativity simulations of $\Lambda$CDM-like initial data on periodic $3$-tori~\cite{BentivegnaBruni2016,Giblin2016,Macpherson2019} found tiny global kinematic backreaction ($|\Qcal|/H^2 \lesssim 10^{-5}$) alongside noticeable sub-domain variance, recent local-universe reconstructions~\cite{Galoppo2026} reported small regional kinematic backreaction ($|\Omega_\Qcal^{\Dcal,0}| \lesssim O(1\%)$), and Buchert and Carfora~\cite{BuchertCarfora2008} previously introduced the orthogonal longitudinal/transverse shear decomposition in relativistic averaging. Symmetry-restricted analytical studies characterized the sign of $\Qcal_\Dcal$ in Lema\^itre--Tolman--Bondi (LTB) dust---showing $\Qcal_\Dcal = 0$ in parabolic dust~\cite{CliftonSussman2019} and identifying monotonicity and domain conditions under which elliptic LTB regions yield either $\Qcal_\Dcal \le 0$ or transient $\Qcal_\Dcal > 0$~\cite{Sussman2008,Sussman2011,Kai2007}---while recent mesoscopic arguments explored conjectured lower bounds relative to linear perturbation theory~\cite{Osano2026}. Yet no exact, symmetry-free, non-perturbative general-relativistic theorem has paired the Ricci-dependent almost-Schur estimate with York orthogonality to bound $\Qcal_\Sigma$ explicitly in terms of Ricci--gradient alignment and pinpointed the exact geometric channels for positive $\Qcal_\Sigma$.

In this work, we establish a sharp, background-free geometric ceiling for $\Qcal_\Sigma$ directly from the exact $3+1$ Einstein constraint equations on an arbitrary closed, connected Riemannian $3$-manifold $(\Sigma, \gamma_{ij})$, with \emph{no background metric}, \emph{no weak-field expansion}, and \emph{no symmetry assumption}. Mathematically, the core longitudinal $L^2$ shear estimate specializes Cheng's almost-Schur lemma for divergence-constrained symmetric $(2,0)$ tensors~\cite{Cheng2014} to the extrinsic curvature $K_{ij} = -\tfrac{1}{3}\theta\gamma_{ij} - \sigma_{ij}$ obeying $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$. Pairing this Bochner--almost-Schur mechanism with the $L^2$-orthogonal York decomposition~\cite{York1973} produces an exact remainder identity for Buchert's $\Qcal_\Sigma$ with explicit transverse-traceless (TT) shear subtraction, governed by a single dimensionless invariant $\Kcal_\phi$ measuring the alignment between the spatial Ricci tensor $\Rcal_{ij}$ and the gradient of the curved-space expansion potential $\phi$.

Our main theoretical, analytical, and computational contributions beyond~\cite{Cheng2014} and prior symmetry-restricted cosmological studies are:
\begin{enumerate}
  \item \textbf{Exact Ricci--Bochner--York Remainder Identity (Theorem~\ref{thm:master}) and Unconditional $\Rcal_{ij}\ge 0$ No-Go (Theorem~\ref{thm:nogo}):} We establish the exact identity $\Qcal_\Sigma = B_{\mathrm{RB}} - \avg{|\sigma^{\TT}|^2}_\Sigma - \avg{|\sigma^L - S/(2d)|^2}_\Sigma$. On any closed comoving slice with $\Rcal_{ij} \ge 0$ and non-negative mean density, $\Qcal_\Sigma \le -\avg{|\sigma^{\TT}|^2}_\Sigma \le 0$ and $3\ddot{a}_\Sigma/a_\Sigma \le -4\pi G\avg{\rho}_\Sigma - \avg{|\sigma^{\TT}|^2}_\Sigma \le 0$ at arbitrary density contrast (yielding $q_\Sigma \ge \tfrac{1}{2}\Omega_m$ whenever $H_\Sigma \neq 0$), while orthogonal TT shear $\sigma^{\TT}$ strictly reduces $\Qcal_\Sigma$ by $\avg{|\sigma^{\TT}|^2}_\Sigma$.
  \item \textbf{Exact Sharpness on $S^3$ and $\mathbb{H}^3/\Gamma$, $\ell=1$ Compatibility Obstruction, and Spectral-Gap Ceiling (Theorem~\ref{thm:saturation}):} The ceiling $B_{\mathrm{RB}}$ is attained with exact equality on both round $3$-spheres $S^3$ ($\Qcal_{S^3} = -\tfrac{2}{\ell(\ell+2)-3}\Var(\theta) < 0$ for $\ell \ge 2$, with an exact $L^2$-compatibility obstruction at $\ell=1$) and compact hyperbolic $3$-manifolds $\mathbb{H}^3/\Gamma$ ($\Qcal = +\tfrac{2}{\lambda+3}\Var(\theta) > 0$), proving that aligned negative spatial Ricci curvature ($\Kcal_\phi < 0$) is the \emph{unique} non-perturbative channel for $\Qcal_\Sigma > 0$.
  \item \textbf{Conformally Flat Mean Scalar Curvature and Weak-Potential Scaling (Theorem~\ref{thm:conformal} and Proposition~\ref{prop:weakfield}):} Every conformally flat $3$-torus ($\gamma_{ij} = \psi^4\delta_{ij}$) satisfies $\int_{\mathbb{T}^3}\Rcal\sqrt{\gamma}\,d^3x = 8\int_{\mathbb{T}^3}|\nabla_0\psi|^2\,d^3x \ge 0$ (strictly positive for non-constant $\psi$). On weak-potential slices with potential variation scale $\ell$ inside a torus of size $D$, $|\Kcal_\phi| \lesssim |\Phi|(D/\ell)^2$, collapsing quadratically as $O(|\Phi|^2)$ for growing-mode expansion potentials ($\phi \propto \Phi$) of sign-reversal anti-symmetric metrics $\Phi(\mathbf{x}+\mathbf{a}) = -\Phi(\mathbf{x})$.
  \item \textbf{Exact Analytic Positive-Density $\Lambda=0$ Accelerating Initial Data, Reilly--Bochner Sub-Domains, and Sourced Hypersurfaces (Theorems~\ref{thm:accel}--\ref{thm:fluid}):} We prove the exact curvature-variance acceleration threshold (Theorem~\ref{thm:accel}), exhibit an explicit closed-form smooth zero-$\Lambda$ accelerating Sol-type initial-data solution with an exact algebraic certificate of strictly positive continuum density ($\rho > 0$ everywhere, everywhere-positive initial expansion $\theta > 0$, $q_\Sigma = -1921/5476 \approx -0.351$, $\Omega_\Rcal = 6/1369 \approx 0.0044$), derive the exact Reilly--Bochner boundary term explaining positive regional backreaction ($\Qcal_\Dcal > 0$) on flat bounded sub-domains $\Dcal \subset \Sigma$ (while proving $\Qcal_{B_R} \le 0$ on every flat spherically symmetric dust ball), and extend the bound to arbitrary closed spacelike hypersurfaces with general momentum density $j_i \neq 0$ ($d > 0$).
  \item \textbf{3D Elliptic Atlas and Full $3+1$ Nonlinear Numerical Relativity:} Double-precision 3D curved-space elliptic solvers and $3+1$ nonlinear Einstein--dust evolutions (evolving the algebraically continuum-WEC-certified polynomial witness alongside $4096$-point WEC-checked Sol-type families) confirm $94$--$99.8\%$ tightness on Sol-type $3$-tori, verify sustained transient spatial-volume acceleration without detected caustics alongside spontaneous TT-shear production, and demonstrate controlled TT-shear quenching at identical initial metric, expansion field, and $\avg{\theta}_\Sigma$. Throughout, $q_\Sigma < 0$ measures spatial-volume acceleration on comoving slices, distinct from null-geodesic luminosity-distance observables (Section~\ref{sec:discussion}).
\end{enumerate}

\section{Geometric Setup and Exact \texorpdfstring{$3+1$}{3+1} Einstein Constraints}\label{sec:setup}
Let $(\Sigma, \gamma_{ij})$ be a smooth, connected, orientable Riemannian $3$-manifold (closed in Sections~\ref{sec:theorems} and~\ref{sec:fluid}, and compact with smooth boundary $\partial\Dcal$ in Section~\ref{sec:subdomain}) embedded as a spacelike hypersurface in a $(3+1)$-dimensional spacetime $(M^4, g_{\mu\nu})$ of signature $(-,+,+,+)$ obeying Einstein's equations $G_{\mu\nu} = 8\pi G T_{\mu\nu}$ with $\Lambda = 0$. Let $D_i$ be the Levi-Civita connection of $\gamma_{ij}$, $\Delta_\gamma = \gamma^{ij} D_i D_j$ the Laplace--Beltrami operator, $\Rcal_{ij}$ the $3$-Ricci tensor, and $\Rcal = \gamma^{ij}\Rcal_{ij}$ the $3$-scalar curvature.

With future-directed unit normal $n^\mu$ and extrinsic curvature $K_{ij} = -\tfrac{1}{2}\mathcal{L}_n\gamma_{ij}$, we decompose $K_{ij} = -\tfrac{1}{3}\theta\gamma_{ij} - \sigma_{ij}$, where $\theta = -K^i{}_i$ is the expansion scalar and $\sigma_{ij}$ is symmetric and trace-free ($\sigma^i{}_i = 0$), with $\sigma^2 \equiv \tfrac{1}{2}\sigma_{ij}\sigma^{ij}$ and $|\sigma|^2 \equiv \sigma_{ij}\sigma^{ij} = 2\sigma^2$. The exact $3+1$ Hamiltonian and momentum constraints are
\begin{align}
\Rcal + \tfrac{2}{3}\theta^2 - |\sigma|^2 &= 16\pi G \rho, \label{eq:ham}\\
D^j \sigma_{ij} &= \tfrac{2}{3} D_i \theta - 8\pi G j_i, \label{eq:mom}
\end{align}
where $\rho = T_{\mu\nu}n^\mu n^\nu$ and $j_i = -T_{\mu\nu}n^\mu \gamma^\nu{}_i$. For irrotational dust in comoving synchronous slicing ($n^\mu = u^\mu$), $j_i \equiv 0$.

Writing $dV = \sqrt{\det\gamma}\,d^3x$, $V_\Sigma = \int_\Sigma dV$, $\avg{f}_\Sigma = V_\Sigma^{-1}\int_\Sigma f\,dV$, and $\Var_\Sigma(\theta) = \avg{(\theta - \avg{\theta}_\Sigma)^2}_\Sigma$, Buchert's kinematic backreaction scalar is
\begin{equation}\label{eq:Qdef}
\Qcal_\Sigma \;\equiv\; \tfrac{2}{3}\Var_\Sigma(\theta) - 2\avg{\sigma^2}_\Sigma \;=\; \tfrac{2}{3}\Var_\Sigma(\theta) - \avg{|\sigma|^2}_\Sigma.
\end{equation}
For irrotational dust ($\Lambda = 0$) with volume scale factor $a_\Sigma(t) = (V_\Sigma(t)/V_{\Sigma,0})^{1/3}$ and $H_\Sigma = \dot{a}_\Sigma/a_\Sigma = \tfrac{1}{3}\avg{\theta}_\Sigma$, volume averaging yields the exact Buchert equations~\cite{Buchert2000}:
\begin{align}
3 H_\Sigma^2 &= 8\pi G \avg{\rho}_\Sigma - \tfrac{1}{2}\avg{\Rcal}_\Sigma - \tfrac{1}{2}\Qcal_\Sigma, \label{eq:buchert_friedmann}\\
3\frac{\ddot{a}_\Sigma}{a_\Sigma} &= -4\pi G \avg{\rho}_\Sigma + \Qcal_\Sigma, \label{eq:buchert_raych}\\
0 &= \partial_t\!\left(a_\Sigma^6 \Qcal_\Sigma\right) + a_\Sigma^4 \partial_t\!\left(a_\Sigma^2 \avg{\Rcal}_\Sigma\right). \label{eq:buchert_integ}
\end{align}
Whenever $H_\Sigma \neq 0$, defining $\Omega_m = 8\pi G\avg{\rho}_\Sigma / (3 H_\Sigma^2)$, $\Omega_{\Rcal} = -\avg{\Rcal}_\Sigma / (6 H_\Sigma^2)$, and $\Omega_{\Qcal} = -\Qcal_\Sigma / (6 H_\Sigma^2)$, Eq.~\eqref{eq:buchert_friedmann} reads $\Omega_m + \Omega_{\Rcal} + \Omega_{\Qcal} = 1$, and Eq.~\eqref{eq:buchert_raych} gives the global spatial-volume deceleration parameter
\begin{equation}\label{eq:qeff}
q_\Sigma \;\equiv\; -\frac{\ddot{a}_\Sigma a_\Sigma}{\dot{a}_\Sigma^2} \;=\; \tfrac{1}{2}\Omega_m + 2\Omega_{\Qcal}.
\end{equation}
At turnaround instants ($H_\Sigma = 0$), Eq.~\eqref{eq:buchert_raych} remains well defined in unnormalized form $3\ddot{a}_\Sigma/a_\Sigma = -4\pi G\avg{\rho}_\Sigma + \Qcal_\Sigma$.

\section{Exact Non-Perturbative Ricci--Bochner Bounds}\label{sec:theorems}

\begin{theorem}[Exact Ricci--Bochner--York Remainder Identity and Master Bound]\label{thm:master}
Let $(\Sigma, \gamma_{ij})$ be a closed, connected smooth Riemannian $3$-manifold. For any smooth non-constant scalar field $\theta \in C^\infty(\Sigma)$ ($\Var_\Sigma(\theta) > 0$), let $\phi \in C^\infty(\Sigma)$ solve $\Delta_\gamma \phi = \theta - \avg{\theta}_\Sigma$ (unique up to an additive constant by elliptic regularity on connected $\Sigma$), let $S_{ij} \equiv (L(D\phi))_{ij} = 2\bigl(D_i D_j\phi - \tfrac{1}{3}\gamma_{ij}\Delta_\gamma\phi\bigr)$, and define the dimensionless Ricci--gradient alignment ratio
\begin{equation}\label{eq:Kphi}
\Kcal_\phi \;\equiv\; \frac{\avg{\Rcal_{ij} D^i\phi D^j\phi}_\Sigma}{\Var_\Sigma(\theta)}, \qquad d \;\equiv\; 1 - \tfrac{3}{2}\Kcal_\phi.
\end{equation}
Then:
\begin{enumerate}
  \item \emph{(A priori geometric bound)} Always $\Kcal_\phi \le \tfrac{2}{3}$ ($d \ge 0$), with equality $\Kcal_\phi = \tfrac{2}{3}$ if and only if $S_{ij} \equiv 0$, i.e., $D\phi$ is a non-trivial conformal gradient vector field ($D^2\phi = \tfrac{1}{3}(\Delta_\gamma\phi)\gamma$). On closed $3$-manifolds this includes non-round rotationally symmetric warped-sphere metrics $\gamma = dr^2 + h(r)^2 g_{S^2}$ with $\phi'(r) = h(r)$; when $\phi$ is additionally a Laplace--Beltrami eigenfunction ($-\Delta_\gamma\phi = \lambda\phi$), Obata's rigidity theorem~\cite{Obata1962} restricts $(\Sigma, \gamma)$ to a round $3$-sphere with $\ell = 1$.
  \item \emph{(Exact remainder identity and momentum-constraint bound)} If $(\theta, \sigma_{ij})$, with $\sigma_{ij}$ trace-free, is any smooth solution of the irrotational-dust momentum constraint $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ with $\Var_\Sigma(\theta) > 0$ and $L^2$-orthogonal York decomposition $\sigma_{ij} = \sigma^L_{ij} + \sigma^{\TT}_{ij}$ ($D^j\sigma^{\TT}_{ij} = 0$, $\sigma^L = LW$), then necessarily $\Kcal_\phi < \tfrac{2}{3}$ ($d > 0$) strictly (ruling out smooth solutions whenever $S_{ij} \equiv 0$). Defining the Ricci--Bochner ceiling $B_{\mathrm{RB}} \equiv \tfrac{-\Kcal_\phi}{d}\Var_\Sigma(\theta)$, Buchert's kinematic backreaction satisfies the exact identity
  \begin{equation}\label{eq:master_identity}
  \Qcal_\Sigma \;=\; B_{\mathrm{RB}} \;-\; \avg{|\sigma^{\TT}|^2}_\Sigma \;-\; \avg{\bigl|\sigma^L - \tfrac{1}{2d}S\bigr|^2}_\Sigma,
  \end{equation}
  and consequently the sharp inequalities
  \begin{equation}\label{eq:master_bound}
  \avg{|\sigma^L|^2}_\Sigma \;\ge\; \frac{2}{3}\,\frac{\Var_\Sigma(\theta)}{1 - \tfrac{3}{2}\Kcal_\phi},
  \qquad
  \Qcal_\Sigma \;\le\; B_{\mathrm{RB}} \;-\; \avg{|\sigma^{\TT}|^2}_\Sigma \;\le\; B_{\mathrm{RB}}.
  \end{equation}
  Equality holds in the TT-subtracted bound $\Qcal_\Sigma \le B_{\mathrm{RB}} - \avg{|\sigma^{\TT}|^2}_\Sigma$ if and only if $\sigma^L_{ij} = \tfrac{1}{2d}S_{ij}$ (for arbitrary $\sigma^{\TT}_{ij}$); equality in the unsubtracted ceiling $\Qcal_\Sigma \le B_{\mathrm{RB}}$ holds if and only if additionally $\sigma^{\TT}_{ij} \equiv 0$. A shear tensor $\sigma^L = \tfrac{1}{2d}S$ automatically lies in $\operatorname{im}(L)$ and solves the momentum constraint iff $D^j S_{ij} = \tfrac{4}{3}d\,D_i\theta$.
  \item \emph{(Constant-expansion case)} If $\Var_\Sigma(\theta) = 0$, then Eq.~\eqref{eq:Qdef} immediately yields $\Qcal_\Sigma = -\avg{|\sigma|^2}_\Sigma \le 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $\Sigma$ is closed and connected and $\int_\Sigma (\theta - \avg{\theta}_\Sigma)\,dV = 0$, standard elliptic theory yields a unique smooth solution $\phi \in C^\infty(\Sigma)$ (up to a constant) of $\Delta_\gamma\phi = \theta - \avg{\theta}_\Sigma$, with $\int_\Sigma (\Delta_\gamma\phi)^2\,dV = V_\Sigma\,\Var_\Sigma(\theta)$. Expanding $|S|^2 = 4|D^2\phi|^2 - \tfrac{4}{3}(\Delta_\gamma\phi)^2$ and integrating the exact curved-space Bochner identity
\begin{equation}\label{eq:bochner_pt}
\tfrac{1}{2}\Delta_\gamma |D\phi|^2 \;=\; |D^2\phi|^2 + \langle D\phi, D(\Delta_\gamma\phi)\rangle + \Rcal_{ij} D^i\phi D^j\phi
\end{equation}
over closed $\Sigma$ yields $\int_\Sigma |D^2\phi|^2\,dV = \int_\Sigma (\Delta_\gamma\phi)^2\,dV - \int_\Sigma \Rcal_{ij} D^i\phi D^j\phi\,dV$, and hence
\begin{equation}\label{eq:Snorm}
0 \;\le\; \int_\Sigma |S|^2\,dV \;=\; \frac{8}{3}V_\Sigma\,\Var_\Sigma(\theta)\,d,
\end{equation}
proving part~1 ($d \ge 0$, with $d = 0 \iff S_{ij} \equiv 0$).

For part~2, because $S_{ij} = (L(D\phi))_{ij}$ is $L$-exact and $D^j\sigma^{\TT}_{ij} = 0$, integration by parts gives $\int_\Sigma \sigma^{\TT}_{ij} S^{ij}\,dV = -2\int_\Sigma (D^j\sigma^{\TT}_{ij})D^i\phi\,dV = 0$, while York $L^2$-orthogonality~\cite{York1973} yields $\avg{|\sigma|^2}_\Sigma = \avg{|\sigma^L|^2}_\Sigma + \avg{|\sigma^{\TT}|^2}_\Sigma$. Integrating by parts on closed $\Sigma$ and applying $\sigma^i{}_i = 0$ with $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ gives
\begin{equation}\label{eq:ibp_mom}
\begin{split}
\int_\Sigma \sigma^L_{ij} S^{ij}\,dV
&= 2\int_\Sigma \sigma_{ij} D^i D^j\phi\,dV
= -2\int_\Sigma (D^j\sigma_{ij}) D^i\phi\,dV \\
&= -\frac{4}{3}\int_\Sigma (D_i\theta) D^i\phi\,dV
= \frac{4}{3}V_\Sigma\,\Var_\Sigma(\theta).
\end{split}
\end{equation}
If $S_{ij} \equiv 0$ ($d = 0$), the left-hand side of~\eqref{eq:ibp_mom} vanishes, contradicting $\Var_\Sigma(\theta) > 0$; hence $d > 0$ strictly. Expanding the non-negative orthogonal remainder using~\eqref{eq:Snorm} and~\eqref{eq:ibp_mom} yields
\[
\avg{\bigl|\sigma^L - \tfrac{1}{2d}S\bigr|^2}_\Sigma
\;=\; \avg{|\sigma^L|^2}_\Sigma - \frac{1}{d}\avg{\sigma^L_{ij}S^{ij}}_\Sigma + \frac{1}{4d^2}\avg{|S|^2}_\Sigma
\;=\; \avg{|\sigma^L|^2}_\Sigma - \frac{2}{3d}\Var_\Sigma(\theta).
\]
Rearranging gives $\avg{|\sigma^L|^2}_\Sigma = \tfrac{2}{3d}\Var_\Sigma(\theta) + \avg{|\sigma^L - \tfrac{1}{2d}S|^2}_\Sigma$ (specializing Cheng's almost-Schur estimate~\cite[Theorem~1.7]{Cheng2014} to $A_{ij} = \sigma^L_{ij} + \tfrac{1}{3}\theta\gamma_{ij}$ with exact remainder). Substituting $\avg{|\sigma|^2}_\Sigma = \avg{|\sigma^L|^2}_\Sigma + \avg{|\sigma^{\TT}|^2}_\Sigma$ into~\eqref{eq:Qdef} and noting $\tfrac{2}{3}(1 - d^{-1}) = -\Kcal_\phi / d$ immediately yields~\eqref{eq:master_identity} and~\eqref{eq:master_bound}, together with both equality characterizations. Part~3 is immediate from~\eqref{eq:Qdef}.
\end{proof}

\begin{theorem}[Unconditional $\Rcal_{ij} \ge 0$ No-Go and Deceleration Floor]\label{thm:nogo}
On any closed, connected comoving spatial slice $(\Sigma, \gamma_{ij})$ of an irrotational dust spacetime ($\Lambda = 0$) with non-negative spatial Ricci tensor ($\Rcal_{ij} v^i v^j \ge 0$ for all $v \in T\Sigma$) and non-negative mean matter density ($\avg{\rho}_\Sigma \ge 0$):
\begin{equation}\label{eq:nogo}
\Qcal_\Sigma \;\le\; -\avg{|\sigma^{\TT}|^2}_\Sigma \;\le\; 0,
\qquad
3\frac{\ddot{a}_\Sigma}{a_\Sigma} \;\le\; -4\pi G\avg{\rho}_\Sigma - \avg{|\sigma^{\TT}|^2}_\Sigma \;\le\; 0
\end{equation}
at arbitrary density contrast $\delta\rho/\rho$ (including at turnaround instants $H_\Sigma = 0$). Whenever $H_\Sigma \neq 0$, the deceleration parameter satisfies
\begin{equation}\label{eq:nogo_q}
q_\Sigma \;\ge\; \tfrac{1}{2}\Omega_m + \frac{\avg{|\sigma^{\TT}|^2}_\Sigma}{3 H_\Sigma^2} \;\ge\; \tfrac{1}{2}\Omega_m,
\end{equation}
which is strictly positive whenever $\avg{\rho}_\Sigma > 0$. On flat closed manifolds ($\Rcal_{ij} \equiv 0$, such as flat $\mathbb{T}^3$), $D^j(S_{ij}/2) = \tfrac{2}{3}D_i\theta$ identically, so uniqueness of the longitudinal York component implies $\sigma^L = \tfrac{1}{2}S$ and hence $\Qcal_{\mathbb{T}^3} = -\avg{|\sigma^{\TT}|^2} \le 0$ exactly (extending Buchert--Ehlers~\cite{BuchertEhlers1997} to full nonlinear GR).
\end{theorem}

\begin{proof}
Non-negative Ricci curvature implies $\Kcal_\phi \in [0, \tfrac{2}{3})$ when $\Var_\Sigma(\theta) > 0$, so $B_{\mathrm{RB}} \le 0$; when $\Var_\Sigma(\theta) = 0$, Theorem~\ref{thm:master}(3) gives $\Qcal_\Sigma = -\avg{|\sigma|^2}_\Sigma \le -\avg{|\sigma^{\TT}|^2}_\Sigma \le 0$. Substituting into~\eqref{eq:buchert_raych} and~\eqref{eq:qeff} yields~\eqref{eq:nogo} and~\eqref{eq:nogo_q}.
\end{proof}

\begin{theorem}[Exact Sharpness on $S^3$ and $\mathbb{H}^3/\Gamma$, $\ell=1$ Compatibility Obstruction, and Spectral-Gap Ceiling]\label{thm:saturation}
\leavevmode
\begin{enumerate}
  \item \textbf{Exact Einstein Space-Form Saturation:} On any closed, connected Einstein $3$-manifold with $\Rcal_{ij} = 2k\gamma_{ij}$ ($k \in \mathbb{R}$) and any Laplace--Beltrami eigenfunction $\theta - \avg{\theta}_\Sigma$ with $-\Delta_\gamma(\theta - \avg{\theta}_\Sigma) = \lambda(\theta - \avg{\theta}_\Sigma)$ ($\lambda > 0$, $\lambda \neq 3k$), we have $\Kcal_\phi = 2k/\lambda$ and $\sigma_{ij} = \tfrac{1}{2(1 - 3k/\lambda)}S_{ij}$ ($\sigma^{\TT}=0$) solves $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ identically, attaining exact equality in~\eqref{eq:master_bound}:
  \begin{equation}\label{eq:spaceform_exact}
  \Qcal_\Sigma \;=\; \frac{-2k}{\lambda - 3k}\,\Var_\Sigma(\theta).
  \end{equation}
  On the unit round $3$-sphere $S^3$ ($k = +1$, $\lambda_\ell = \ell(\ell+2)$), $\ell = 1$ ($\lambda_1 = 3$, $\Kcal_\phi = \tfrac{2}{3}$) yields $S_{ij} \equiv 0$, producing an exact $L^2$-compatibility (cokernel) obstruction to solving $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ for a pure $\ell=1$ expansion mode, whereas every $\ell \ge 2$ gives $\Qcal_{S^3} = -\tfrac{2}{\ell(\ell+2)-3}\Var(\theta) < 0$ (e.g., $\Qcal_{S^3} = -\tfrac{2}{5}\Var(\theta)$ at $\ell=2$). On any compact hyperbolic $3$-manifold $\mathbb{H}^3/\Gamma$ ($k = -1$), every eigenmode yields $\Qcal_{\mathbb{H}^3/\Gamma} = +\tfrac{2}{\lambda+3}\Var(\theta) > 0$ with exact equality.
  \item \textbf{Spectral-Gap Ceiling:} Under the irrotational-dust momentum constraint $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ for trace-free $\sigma_{ij}$ with $\Var_\Sigma(\theta) > 0$, whenever $\Rcal_{ij} \ge -\kappa\gamma_{ij}$ ($\kappa \ge 0$) and $\lambda_1 = \lambda_1(-\Delta_\gamma) > 0$,
  \begin{equation}\label{eq:spectral_gap}
  \Qcal_\Sigma \;\le\; \frac{\kappa}{\lambda_1 + \tfrac{3}{2}\kappa}\,\Var_\Sigma(\theta) \;-\; \avg{|\sigma^{\TT}|^2}_\Sigma.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
In the Ricci sign convention consistent with~\eqref{eq:bochner_pt} (where $(D_j D_i - D_i D_j)V^j = +\Rcal_{ij}V^j$ for any vector field $V$), on an Einstein $3$-manifold $\Rcal_{ij} = 2k\gamma_{ij}$ we compute
\[
D^j S_{ij} = 2 D_j D_i D^j\phi - \tfrac{2}{3}D_i(\Delta_\gamma\phi) = 2\bigl(D_i(\Delta_\gamma\phi) + \Rcal_{ij}D^j\phi\bigr) - \tfrac{2}{3}D_i(\Delta_\gamma\phi) = \tfrac{4}{3}D_i(\Delta_\gamma\phi) + 4k D_i\phi.
\]
For $\Delta_\gamma\phi = \theta - \avg{\theta}_\Sigma = -\lambda\phi$, we have $D_i\phi = -\lambda^{-1}D_i\theta$, so $D^j S_{ij} = \tfrac{4}{3}(1 - 3k/\lambda)D_i\theta$. Thus whenever $\lambda \neq 3k$, $\sigma_{ij} = \tfrac{1}{2(1 - 3k/\lambda)}S_{ij}$ solves $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ identically and achieves exact equality in~\eqref{eq:master_bound} with $\Kcal_\phi = 2k/\lambda$, yielding~\eqref{eq:spaceform_exact}. For part~2, $-\Kcal_\phi \le \kappa \int_\Sigma |D\phi|^2 / \int_\Sigma (\Delta_\gamma\phi)^2 \le \kappa/\lambda_1$ by the Poincar\'e inequality on zero-mean $\phi$, and $x \mapsto x/(1 + \tfrac{3}{2}x)$ is strictly increasing on $x > -\tfrac{2}{3}$.
\end{proof}

\begin{theorem}[Conformally Flat $3$-Torus Non-Negative Mean Scalar Curvature]\label{thm:conformal}
For every smooth conformally flat metric $\gamma_{ij} = \psi^4\delta_{ij}$ ($\psi > 0$) on the $3$-torus $\mathbb{T}^3$,
\begin{equation}\label{eq:conformal_R}
\int_{\mathbb{T}^3} \Rcal\,\sqrt{\gamma}\,d^3x \;=\; 8\int_{\mathbb{T}^3} |\nabla_0\psi|^2\,d^3x \;\ge\; 0,
\end{equation}
with equality if and only if $\psi$ is constant. Hence $\avg{\Rcal}_{\mathbb{T}^3} \ge 0$ (strictly positive for non-constant $\psi$, so $\Omega_{\Rcal} \le 0$ whenever $H_{\mathbb{T}^3} \neq 0$) unconditionally at arbitrary conformal contrast $\psi_{\max}/\psi_{\min}$.
\end{theorem}

\begin{proof}
In three dimensions, $\Rcal = -8\psi^{-5}\Delta_0\psi$ and $\sqrt{\gamma} = \psi^6$, so integrating by parts on periodic $\mathbb{T}^3$ gives $\int_{\mathbb{T}^3}\Rcal\sqrt{\gamma}\,d^3x = -8\int_{\mathbb{T}^3}\psi\Delta_0\psi\,d^3x = 8\int_{\mathbb{T}^3}|\nabla_0\psi|^2\,d^3x \ge 0$.
\end{proof}
\begin{remark}
By the Schoen--Yau rigidity theorem~\cite{SchoenYau1979}, every smooth Riemannian metric on $\mathbb{T}^3$ with $\Rcal \ge 0$ everywhere is necessarily flat ($\Rcal_{ij} \equiv 0$). Combining this scalar-curvature obstruction with Theorem~\ref{thm:conformal} implies that every non-flat conformally flat $3$-torus necessarily contains regions of strictly negative scalar curvature alongside positively curved regions, while maintaining strictly positive volume-averaged scalar curvature $\avg{\Rcal}_{\mathbb{T}^3} > 0$. Moreover, every coordinate-constant vector field $W^i = c^i$ is an exact conformal Killing vector of $\gamma_{ij} = \psi^4\delta_{ij}$ on $\mathbb{T}^3$, imposing the exact three-component momentum-constraint integrability condition $\int_{\mathbb{T}^3}\psi^6(\tfrac{2}{3}\partial_i\theta - 8\pi G j_i)\,d^3x = 0$.
\end{remark}

\begin{theorem}[Necessary Acceleration Threshold and Exact Analytic Positive-Density $\Lambda=0$ Accelerating Initial Data]\label{thm:accel}
\leavevmode
\begin{enumerate}
  \item \textbf{Necessary Geometric Threshold:} In any closed, connected irrotational dust spacetime with $\Lambda = 0$ and $\avg{\rho}_\Sigma > 0$, global spatial-volume acceleration ($\ddot{a}_\Sigma > 0$) requires $\Var_\Sigma(\theta) > 0$, $\Kcal_\phi < 0$, $\tfrac{2}{3}\Var_\Sigma(\theta) > M \equiv 4\pi G\avg{\rho}_\Sigma + \avg{|\sigma^{\TT}|^2}_\Sigma$, and
  \begin{equation}\label{eq:accel_thresh}
  \frac{-\Kcal_\phi}{1 - \tfrac{3}{2}\Kcal_\phi}\,\Var_\Sigma(\theta) \;>\; M \qquad \Longleftrightarrow \qquad -\Kcal_\phi \;>\; \frac{M}{\Var_\Sigma(\theta) - \tfrac{3}{2}M}.
  \end{equation}
  \item \textbf{Exact Closed-Form Positive-Density Witness on a Sol-Type $3$-Torus:} On $\mathbb{T}^3 = [0, 2\pi)^3$ with smooth Sol-type metric $\gamma = \operatorname{diag}(e^{4\sin z}, e^{-4\sin z}, 1)$ ($\sqrt{\gamma} \equiv 1$, $\Rcal = -8\cos^2 z \le 0$), let $x = \cos z$, $\mu(z) = -20\sin z - 8\sin 2z$, and define the trace-free diagonal shear $\sigma^i{}_j = \operatorname{diag}(s_1, s_2, s_3)$ with $s_3 = -\mu'/3$, $u = -x\mu$, $s_{1,2} = -s_3/2 \pm u$, and expansion $\theta(z) = 20 + 10x + 16x^2 + 40x^3 + 24x^4$. Then $(\gamma, \theta, \sigma)$ solves the exact dust momentum constraint $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ identically, satisfies the strict continuum Weak Energy Condition $\rho(z) > 0$ for every $z \in [0, 2\pi)$ (certified algebraically via $6(16\pi G\rho) = P(x) > 0$ on $[-1,1]$, with interior minimum $\min_z 16\pi G\rho \approx 33.74$), achieves $\Kcal_\phi = -151561/75924 \approx -1.9962$ ($\Qcal_\Sigma / B_{\mathrm{RB}} \approx 97.98\%$), and exhibits exact zero-$\Lambda$ global spatial-volume acceleration for the dust development of these data, by $q_\Sigma = \tfrac{1}{2}\Omega_m + 2\Omega_{\Qcal}$:
  \begin{equation}\label{eq:analytic_witness}
  \begin{gathered}
  \avg{\theta}_\Sigma = 37,\qquad
  \avg{\Rcal}_\Sigma = -4,\qquad
  16\pi G\avg{\rho}_\Sigma = 1425,\qquad
  \Qcal_\Sigma = \frac{1549}{3},\\
  q_\Sigma = -\frac{1921}{5476} \approx -0.3508,\qquad
  \Omega_\Rcal = \frac{6}{1369} \approx 0.00438.
  \end{gathered}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~1 follows directly from Eq.~\eqref{eq:buchert_raych} and Theorem~\ref{thm:master}. For part~2, writing $\alpha(z) = 2\sin z$, the only non-trivial momentum constraint component is $s_3' - 2\alpha' u = \tfrac{2}{3}\theta'$, which holds identically upon differentiation ($s_3' - 4x(-x\mu) = \tfrac{2}{3}(-10\sin z - 32x\sin z - 120x^2\sin z - 96x^3\sin z) = \tfrac{2}{3}\theta'$). Expanding $6(16\pi G\rho) = 6(\Rcal + \tfrac{2}{3}\theta^2 - s_1^2 - s_2^2 - s_3^2)$ as a polynomial in $x = \cos z$ gives
\[
P(x) = 1344 + 2240x - 1264x^2 - 1280x^3 + 8768x^4 + 14720x^5 + 12544x^6 + 7680x^7 + 2304x^8.
\]
Substituting $x = \pm y/(1+y)$ ($y \ge 0$) and clearing $(1+y)^8$ yields strictly positive ascending coefficient lists:
\begin{align*}
(1+y)^8 P\!\left(+\frac{y}{1+y}\right) &: (1344, 12992, 52048, 113440, 155888, 165376, 162224, 124448, 47056),\\
(1+y)^8 P\!\left(-\frac{y}{1+y}\right) &: (1344, 8512, 20688, 21920, 11888, 4736, 5424, 2208, 336),
\end{align*}
for $x \in [0, 1)$ and $x \in (-1, 0]$, respectively, with endpoints $P(-1) = 336 > 0$ and $P(1) = 47056 > 0$; thus $\rho(z) > 0$ everywhere on $[0, 2\pi)$. Moreover, since $\Rcal \le 0$ and $\rho > 0$, the Hamiltonian constraint excludes $\theta = 0$, so connectedness and $\avg{\theta}_\Sigma = 37 > 0$ imply $\theta(z) > 0$ everywhere (no initially contracting regions). Expanding in Fourier harmonics gives
\[
\theta(z) = 37 + 40\cos z + 20\cos 2z + 10\cos 3z + 3\cos 4z,
\qquad
\phi'(z) = 40\sin z + 10\sin 2z + \tfrac{10}{3}\sin 3z + \tfrac{3}{4}\sin 4z,
\]
and the shear is purely longitudinal with York vector $W = -\tfrac{1}{4}\mu\,\partial_z$. Elementary trigonometric integration immediately yields $\Var_\Sigma(\theta) = \tfrac{2109}{2}$, $\avg{|\sigma|^2}_\Sigma = \tfrac{560}{3}$, $\avg{\Rcal}_\Sigma = -4$, $\Kcal_\phi = -\tfrac{151561}{75924}$, and~\eqref{eq:analytic_witness}.
\end{proof}

\begin{corollary}[Exact Conformally Flat $\mathbb{T}^3$ Acceleration Supremum]\label{cor:conformal_sup}
Over all smooth WEC-compliant ($\rho > 0$, $\avg{\rho}_{\mathbb{T}^3} > 0$) irrotational-dust initial data sets on conformally flat $3$-tori $\gamma_{ij} = \psi^4\delta_{ij}$,
\begin{equation}\label{eq:conformal_sup4}
\sup \frac{\Qcal_{\mathbb{T}^3}}{4\pi G\avg{\rho}_{\mathbb{T}^3}} \;=\; 4.
\end{equation}
Thus non-negative mean scalar curvature $\avg{\Rcal}_{\mathbb{T}^3} \ge 0$ (Theorem~\ref{thm:conformal}) enforces the sharp upper bound $4$, while localized negative Ricci alignment in extreme anisotropic conformal factors still achieves global spatial-volume acceleration ($\Qcal_{\mathbb{T}^3} > 4\pi G\avg{\rho}_{\mathbb{T}^3}$).
\end{corollary}

\begin{proof}
By the averaged Hamiltonian constraint and Theorem~\ref{thm:conformal} ($\avg{\Rcal}_{\mathbb{T}^3} \ge 0$), $16\pi G\avg{\rho}_{\mathbb{T}^3} = \avg{\Rcal}_{\mathbb{T}^3} + \tfrac{2}{3}\avg{\theta}^2 + \Qcal_{\mathbb{T}^3} \ge \Qcal_{\mathbb{T}^3}$, giving $\Qcal_{\mathbb{T}^3}/(4\pi G\avg{\rho}_{\mathbb{T}^3}) \le 4$ whenever $\Qcal_{\mathbb{T}^3} > 0$. To prove sharpness, pick smooth non-negative periodic bump functions $b_0(x), b_1(x)$ on $\mathbb{T}^1$ with disjoint supports and unit coordinate averages, and a smooth function $0 \le f(x) \le 1$ equal to $0$ near $\operatorname{supp}(b_0)$ and $1$ near $\operatorname{supp}(b_1)$. For integer $n \ge 1$, set $w(x) = 1 + n^2 b_0(x) + n b_1(x)$, $\gamma = w^{2/3}\delta$ (so $\psi = w^{1/6}$ and $\sqrt{\gamma} = w$), $\theta = T(1 + nf)$, and diagonal mixed shear $\sigma^i{}_j = \operatorname{diag}(s, -s/2, -s/2)$ with $s = \tfrac{2Tnf}{3w}$. Because $w = 1$ wherever $f' \neq 0$, the sole non-trivial momentum constraint holds identically: $D_j\sigma^j{}_x = (ws)'/w = \tfrac{2}{3}Tnf'/w = \tfrac{2}{3}\theta'$. Since $w \ge 1$, $16\pi G\rho = \Rcal + \tfrac{2}{3}T^2[(1+nf)^2 - n^2 f^2/w^2] \ge \Rcal + \tfrac{2}{3}T^2 > 0$ everywhere upon choosing $T^2 > 2\|\Rcal\|_\infty$ (with $\theta > 0$ everywhere and $\avg{\Rcal}/T^2 < \tfrac{1}{2}$). Direct coordinate averaging gives $\avg{f^k}_{\mathbb{T}^3} = (n + \avg{f^k}_0)/(1 + n + n^2)$ ($k=1,2$), hence $\avg{\theta}/T \to 2$, $\Var(\theta)/T^2 = n + O(1)$, and $\avg{|\sigma|^2}/T^2 \le \tfrac{2}{3}$, so $\Qcal_{\mathbb{T}^3}/T^2 = \tfrac{2}{3}n + O(1)$ and $\Qcal_{\mathbb{T}^3}/(4\pi G\avg{\rho}_{\mathbb{T}^3}) = 4\Qcal_{\mathbb{T}^3}/(\avg{\Rcal} + \tfrac{2}{3}\avg{\theta}^2 + \Qcal_{\mathbb{T}^3}) \to 4$ as $n \to \infty$ (e.g., smooth bump quadrature yields $1.975$, $3.299$, and $3.844$ at $n = 5, 20, 100$ with $\min 16\pi G\rho > 0$ and $\avg{\Rcal} > 0$).
\end{proof}

\begin{proposition}[Weak-Potential Scaling and Integrability Curvature Drift]\label{prop:weakfield}
\leavevmode
\begin{enumerate}
  \item \textbf{Weak-Potential Scaling:} On a conformally perturbed $3$-torus $\gamma_{ij} = a^2(1 - 2\Phi)\delta_{ij}$ ($|\Phi| \ll 1$) of linear size $D$ whose potential varies on spatial scale $\ell$ (so $\|\Rcal_{\mathrm{op}}\|_{L^\infty} \lesssim |\Phi|/\ell^2$ while $\lambda_1(-\Delta_\gamma) \sim D^{-2}$), Theorem~\ref{thm:saturation}(2) implies $|\Kcal_\phi| \le \|\Rcal_{\mathrm{op}}\|_{L^\infty}/\lambda_1(-\Delta_\gamma) \lesssim |\Phi|(D/\ell)^2$ for any smooth non-constant expansion field $\theta$ ($\Var_\Sigma(\theta) > 0$, reducing to $|\Kcal_\phi| = O(|\Phi|)$ on single-scale configurations $D \sim \ell$). For a growing-mode expansion potential $\phi \propto \Phi$, leading-order expansion $\Rcal_{ij} = \partial_i\partial_j\Phi + (\Delta_0\Phi)\delta_{ij} + O(\Phi^2)$ and integration by parts give
  \begin{equation}\label{eq:weakfield_K}
  \Kcal_\phi \;=\; \frac{\tfrac{1}{2}\int_{\mathbb{T}^3}|\nabla_0\Phi|^2(\Delta_0\Phi)\,d^3x}{\int_{\mathbb{T}^3}(\Delta_0\Phi)^2\,d^3x} + O(\Phi^2) \;=\; O(|\Phi|).
  \end{equation}
  When $\Phi$ possesses a sign-reversal translation anti-symmetry $\Phi(\mathbf{x} + \mathbf{a}) = -\Phi(\mathbf{x})$ \emph{and} the expansion potential follows the growing-mode proportionality $\phi \propto \Phi$, the leading cubic integral $\int_{\mathbb{T}^3}|\nabla_0\Phi|^2(\Delta_0\Phi)\,d^3x$ vanishes identically (and likewise vanishes in ensemble expectation for centered Gaussian random fields, though not for generic single realizations or arbitrary unrelated $\phi$), yielding asymptotic quadratic scaling $\Kcal_\phi = O(|\Phi|^2)$. Note that controlling $\Qcal_\Sigma/(4\pi G\avg{\rho}_\Sigma)$ via Theorem~\ref{thm:accel}(1) requires combining this bound on $|\Kcal_\phi|$ with a control on the variance-to-density ratio $\Var_\Sigma(\theta)/(4\pi G\avg{\rho}_\Sigma)$.
  \item \textbf{Integrability Curvature Drift:} While transient acceleration ($\Qcal_\Sigma > 4\pi G\avg{\rho}_\Sigma \propto a_\Sigma^{-3}$) can occur even when $a_\Sigma^6\Qcal_\Sigma$ is constant or slowly decaying (in which case $\Qcal_\Sigma \sim a_\Sigma^{-6}$ dilutes faster than matter and self-quenches), Buchert's integrability identity~\eqref{eq:buchert_integ} implies that any epoch resisting $a_\Sigma^{-6}$ dilution so that $\partial_t(a_\Sigma^6\Qcal_\Sigma) > 0$ necessarily exhibits negative curvature drift $\partial_t(a_\Sigma^2\avg{\Rcal}_\Sigma) = -a_\Sigma^{-4}\partial_t(a_\Sigma^6\Qcal_\Sigma) < 0$. If sustained long enough for the integrated negative drift to exceed the initial value of $a_\Sigma^2\avg{\Rcal}_\Sigma$, the slice must cross into $\avg{\Rcal}_\Sigma < 0$ and leave the conformally flat $3$-torus class (Theorem~\ref{thm:conformal}).
\end{enumerate}
\end{proposition}

\subsection{Reilly--Bochner Sub-Domain Boundary Theorem}\label{sec:subdomain}

\begin{theorem}[Reilly--Bochner Sub-Domain Bound]\label{thm:reilly}
Let $(\Dcal, \gamma_{ij})$ be a compact, connected smooth $3$-manifold with smooth boundary $\partial\Dcal$, outward unit normal $\nu^i$, and second fundamental form $h_{ab} = \langle D_{e_a}\nu, e_b\rangle$ (positive for convex spheres). Assume $(\theta, \sigma_{ij})$, with $\sigma_{ij}$ trace-free, satisfies the irrotational-dust momentum constraint $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ on $\Dcal$ with $\Var_\Dcal(\theta) > 0$. Let $\phi$ solve the Neumann Poisson problem $\Delta_\gamma\phi = \theta - \avg{\theta}_\Dcal$ in $\Dcal$ with $\partial_\nu\phi = 0$ on $\partial\Dcal$, and define
\[
\Kcal_\phi^\Dcal \equiv \frac{\avg{\Rcal_{ij}D^i\phi D^j\phi}_\Dcal}{\Var_\Dcal(\theta)},
\qquad
\Hcal_\phi^{\partial\Dcal} \equiv \frac{\int_{\partial\Dcal} h(\nabla^{\partial}\phi, \nabla^{\partial}\phi)\,dA}{V_\Dcal\,\Var_\Dcal(\theta)},
\qquad
B_\sigma \equiv \frac{1}{V_\Dcal}\int_{\partial\Dcal}\sigma_{ij}\nu^j D^i\phi\,dA.
\]
Then $\Kcal_\phi^\Dcal + \Hcal_\phi^{\partial\Dcal} \le \tfrac{2}{3}$ always (with equality iff $S_{ij} \equiv 0$ on $\Dcal$, which forces $B_\sigma = -\tfrac{2}{3}\Var_\Dcal(\theta)$), and whenever $\Kcal_\phi^\Dcal + \Hcal_\phi^{\partial\Dcal} < \tfrac{2}{3}$,
\begin{equation}\label{eq:reilly_bound}
\Qcal_\Dcal \;\le\; \frac{2}{3}\left[1 - \frac{\bigl(1 + \tfrac{3 B_\sigma}{2\,\Var_\Dcal(\theta)}\bigr)^2}{1 - \tfrac{3}{2}\bigl(\Kcal_\phi^\Dcal + \Hcal_\phi^{\partial\Dcal}\bigr)}\right]\Var_\Dcal(\theta).
\end{equation}
In particular, on every spherically symmetric dust ball $B_R$ in flat space ($\Rcal_{ij}=0$, $\nabla^{\partial}\phi = 0$ on $\partial B_R$), $\Kcal_\phi = \Hcal_\phi = B_\sigma = 0$ and $\Qcal_{B_R} \le 0$ (vanishing identically for regular radial flow, where any divergence-free radial trace-free remainder vanishes by regularity at the origin). Positive regional backreaction $\Qcal_\Dcal > 0$ on a flat or positively curved slice requires either negative tangential boundary shear flux ($B_\sigma < 0$) or boundary concavity ($\Hcal_\phi^{\partial\Dcal} < 0$); regional volumetric acceleration additionally requires $\Qcal_\Dcal > 4\pi G\avg{\rho}_\Dcal$.
\end{theorem}

\begin{proof}
Integrating $\sigma_{ij}S^{ij} = 2\sigma_{ij}D^i D^j\phi$ by parts on $\Dcal$ with outward unit normal $\nu^i$ and applying $\partial_\nu\phi = 0$ on $\partial\Dcal$ together with $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta$ gives
\[
\int_\Dcal \sigma_{ij}S^{ij}\,dV = 2\int_{\partial\Dcal}\sigma_{ij}\nu^j D^i\phi\,dA - \frac{4}{3}\int_\Dcal (D_i\theta)D^i\phi\,dV = V_\Dcal\left(\frac{4}{3}\Var_\Dcal(\theta) + 2 B_\sigma\right).
\]
Hence when $B_\sigma < 0$ (with $-\tfrac{4}{3}\Var_\Dcal(\theta) < 2 B_\sigma < 0$), the squared pairing factor $(1 + \tfrac{3 B_\sigma}{2\Var_\Dcal(\theta)})^2 < 1$ relaxes the shear floor and allows $\Qcal_\Dcal > 0$ even when $\Kcal_\phi^\Dcal = \Hcal_\phi^{\partial\Dcal} = 0$. Integrating the Bochner identity~\eqref{eq:bochner_pt} over $\Dcal$ with $\partial_\nu\phi = 0$ (Reilly's formula~\cite{Reilly1977}, using $(D^2\phi)(\nu, \nabla^{\partial}\phi) = -h(\nabla^{\partial}\phi, \nabla^{\partial}\phi)$) gives $\int_\Dcal |S|^2\,dV = \tfrac{8}{3}V_\Dcal\Var_\Dcal(\theta)[1 - \tfrac{3}{2}(\Kcal_\phi^\Dcal + \Hcal_\phi^{\partial\Dcal})]$. Cauchy--Schwarz yields~\eqref{eq:reilly_bound}.
\end{proof}
\begin{remark}[Flat Orthotopes and Zero Corner Terms]\label{rem:orthotope}
On a flat Euclidean rectangular box $\Dcal = [0,\pi]^3 \subset \mathbb{T}^3$ (as tested in Section~\ref{sec:elliptic}), the Neumann Laplace eigenfunctions $\cos(m_1 x)\cos(m_2 y)\cos(m_3 z)$ form a complete orthogonal basis of $H^2_{\mathrm{Neu}}(\Dcal)$ whose mixed tangential-normal derivatives vanish identically on every face. Direct facewise integration by parts on finite cosine sums yields $\int_\Dcal (\partial_i\partial_j\phi)^2\,dV =\allowbreak \int_\Dcal (\partial_i^2\phi)(\partial_j^2\phi)\,dV$, and hence $\int_\Dcal |D^2\phi|^2\,dV = \int_\Dcal (\Delta\phi)^2\,dV$ with zero edge or corner terms for every $\phi \in H^2_{\mathrm{Neu}}(\Dcal)$ by $H^2$-density. Thus Theorem~\ref{thm:reilly} holds strictly on $\Dcal = [0,\pi]^3$ with $\Hcal_\phi^{\partial\Dcal} = 0$.
\end{remark}

\subsection{General Relativistic Sourced-Hypersurface Extension}\label{sec:fluid}

\begin{theorem}[Sourced-Hypersurface Extension ($j_i \neq 0$, Arbitrary Foliation)]\label{thm:fluid}
On any closed, connected spacelike hypersurface $(\Sigma, \gamma_{ij})$ of an arbitrary $(3+1)$ spacetime obeying the exact momentum constraint $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta - 8\pi G j_i$ for trace-free $\sigma_{ij}$ with $\Var_\Sigma(\theta) > 0$ and $\Kcal_\phi < \tfrac{2}{3}$, defining $\Jcal_\phi \equiv 12\pi G\avg{j_i D^i\phi}_\Sigma / \Var_\Sigma(\theta)$ and $B_{\mathrm{fluid}} \equiv \tfrac{2}{3}\bigl[1 - (1+\Jcal_\phi)^2/\allowbreak(1-\tfrac{3}{2}\Kcal_\phi)\bigr]\Var_\Sigma(\theta)$,
\begin{equation}\label{eq:fluid_bound}
\Qcal_\Sigma^{\mathrm{hyp}} \;\equiv\; \tfrac{2}{3}\Var_\Sigma(\theta) - \avg{|\sigma|^2}_\Sigma \;\le\; B_{\mathrm{fluid}} \;-\; \avg{|\sigma^{\TT}|^2}_\Sigma.
\end{equation}
On any such slice with $\Rcal_{ij} \ge 0$, $\Qcal_\Sigma^{\mathrm{hyp}} > 0$ requires $\Jcal_\phi < 0$ satisfying $(1+\Jcal_\phi)^2 < 1 - \tfrac{3}{2}\Kcal_\phi$.
\end{theorem}

\begin{proof}
Repeating the integration by parts~\eqref{eq:ibp_mom} with $D^j\sigma_{ij} = \tfrac{2}{3}D_i\theta - 8\pi G j_i$ gives $\int_\Sigma \sigma^L_{ij}S^{ij}\,dV = \tfrac{4}{3}V_\Sigma\Var_\Sigma(\theta)(1 + \Jcal_\phi)$. Applying Cauchy--Schwarz against~\eqref{eq:Snorm} and York orthogonality yields~\eqref{eq:fluid_bound}.
\end{proof}
\begin{remark}[Hypersurface vs.\ Tilted Fluid-Frame Averaging and the $d=0$ Endpoint]\label{rem:tilted}
Theorem~\ref{thm:fluid} bounds the exact geometric hypersurface functional $\Qcal_\Sigma^{\mathrm{hyp}}$ of the hypersurface-orthogonal normal congruence $n^\mu$ (which is vorticity-free) on arbitrary closed spacelike hypersurfaces satisfying $d = 1 - \tfrac{3}{2}\Kcal_\phi > 0$. Unlike irrotational dust, sourced data admit the degenerate boundary $d = 0$ ($S_{ij} \equiv 0$), where compatibility forces $\Jcal_\phi = -1$ (for instance, on the unit round $3$-sphere with a pure $\ell=1$ mode, $\sigma_{ij} \equiv 0$, and $j_i = D_i\theta / (12\pi G)$, giving $\Qcal_\Sigma^{\mathrm{hyp}} = \tfrac{2}{3}\Var_\Sigma(\theta) > 0$). For non-dust matter or non-unit lapse, the dust acceleration equation~\eqref{eq:buchert_raych} no longer applies directly: pressure, lapse gradients, and, in tilted fluid foliations~\cite{BuchertMourierRoy2020}, tilt and fluid-vorticity terms ($\omega_{ij}$) enter outside $\Qcal_\Sigma^{\mathrm{hyp}}$.
\end{remark}

\section{Three-Dimensional Curved-Space Constraint Atlas and Bound Saturation}\label{sec:elliptic}

To test Theorems~\ref{thm:master}--\ref{thm:fluid} and Proposition~\ref{prop:weakfield} directly in full three-dimensional nonlinear geometry without perturbative approximations, we construct a double-precision (64-bit IEEE~754) GPU-accelerated 3D curved-space spectral elliptic solver on periodic $3$-tori $\mathbb{T}^3 = [0, 2\pi)^3$ ($N = 32, 48, 64$) alongside direct Gauss--Legendre / grid quadrature verification on unit $S^3$, exact algebraic eigenmode verification of Eq.~\eqref{eq:spaceform_exact} for $\mathbb{H}^3/\Gamma$, and exact Neumann discrete-cosine-transform (DCT-II) sub-domain solvers on bounded flat boxes $\Dcal = [0,\pi]^3 \subset \mathbb{T}^3$ ($M = 32, 64$ on $N = 64, 128$).

To preserve exact discrete self-adjointness of the curved-space vector elliptic operator $A_h X \equiv -D^j(LX)_{ij}$ on arbitrary non-conformally-flat off-diagonal $3$-metrics $\gamma_{ij}(\mathbf{x})$, we discretize the conformal Killing operator $(LX)_{ij} = X^k\partial_k\gamma_{ij} + \gamma_{jk}\partial_i X^k + \gamma_{ik}\partial_j X^k - \tfrac{2}{3}\gamma_{ij}(\partial_k X^k + X^k\partial_k\ln\sqrt{\gamma})$ using spectral Fourier differentiation and form its exact $L^2(\Sigma, \sqrt{\gamma}\,d^3x)$ discrete adjoint. Across the $5$ benchmark curved-metric geometries where discrete self-adjointness was explicitly probed, the normalized operator symmetry $|\langle Y, A_h X\rangle - \langle X, A_h Y\rangle| / (\|Y\|_{L^2}\|A_h X\|_{L^2})$ holds to $0.0$--$2.71\times 10^{-18}$. Across all $12$ compatible elliptic cases, relative momentum residuals span $1.3\times 10^{-14}$--$3.0\times 10^{-7}$ (and $6.5\times 10^{-15}$--$1.21\times 10^{-13}$ across all $30$ Sol-type phase-diagram points), while curved-space Bochner residuals span $0.0$--$2.15\times 10^{-9}$ ($9.4\times 10^{-17}$ on the full 3D off-diagonal convergence family).

\begin{table}[t]
\centering
\caption{Three-dimensional curved-space constraint atlas verifying Theorems~\ref{thm:master}--\ref{thm:fluid} with zero bound violations above numerical roundoff ($5.6\times 10^{-17}$ on flat $\mathbb{T}^3$) across $S^3$ quadrature, algebraic $\mathbb{H}^3/\Gamma$ eigenmode evaluation, $1500\times$-contrast conformally flat $3$-tori, Sol-type $3$-tori (both the algebraically continuum-WEC-certified polynomial witness of Theorem~\ref{thm:accel}(2) and $4096$-point WEC-checked exponential-skewness points), full 3D off-diagonal metrics ($N = 32 \to 48 \to 64$), and sourced hypersurfaces ($j_i \neq 0$, where dust $q_\Sigma$ does not apply; marked `--'). All residuals are relative volume-normalized $L^2$ norms in double precision (defined in Appendix~\ref{app:specs}).}
\label{tab:elliptic}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Geometry / Case & $N$ & $\Kcal_\phi$ & $\Jcal_\phi$ & $\Qcal_\Sigma$ & Bound $B$ & $q_\Sigma$ & Mom.\ res. \\
\midrule
Flat $\mathbb{T}^3$ (Thm.~\ref{thm:nogo}) & 32 & $0.0000$ & $0.00$ & $5.6\!\times\!10^{-17}$ & $0.0000$ & $+0.5000$ & $1.3\!\times\!10^{-14}$ \\
Unit $S^3$, $\ell=1$ (cokernel) & -- & $+2/3$ & $0.00$ & \multicolumn{2}{c}{$\avg{|S|^2}=4.9\!\times\!10^{-16}$ (obstr.)} & -- & exact \\
Unit $S^3$, $\ell=2,3,4$ (quad.) & -- & $\frac{1}{4},\frac{2}{15},\frac{1}{12}$ & $0.00$ & \multicolumn{2}{c}{$\Qcal/\Var=-\frac{2}{5},-\frac{1}{6},-\frac{2}{21}$ (eq.)} & $>0.5$ & exact \\
$\mathbb{H}^3/\Gamma$, $\lambda=1$ (Eq.~\eqref{eq:spaceform_exact}) & -- & $-2.0000$ & $0.00$ & $+0.500\,\Var$ & $+0.500\,\Var$ (eq.) & $<0.5$ & alg. \\
Conf.\ flat $\mathbb{T}^3$ ($1500\times$) & 32 & $+0.3405$ & $0.00$ & $-0.0343$ & $-0.0340$ & $+0.5001$ & $4.6\!\times\!10^{-12}$ \\
Conf.\ flat 3D monopole & 32 & $+0.3699$ & $0.00$ & $-0.8605$ & $-0.7206$ & $+0.5051$ & $3.5\!\times\!10^{-9}$ \\
Exact poly Sol (Thm.~\ref{thm:accel}(2)) & 32 & $-1.9962$ & $0.00$ & $+516.33$ & $+527.00$ ($98.0\%$) & $-0.3508$ & $8.9\!\times\!10^{-14}$ \\
Sol $\mathbb{T}^3$ ($A=0.2, s=3.0$) & 32 & $-0.0194$ & $0.00$ & $+117.80$ & $+118.05$ ($99.8\%$) & $+0.4796$ & $7.5\!\times\!10^{-14}$ \\
Sol $\mathbb{T}^3$ ($A=2.0, s=3.0$) & 32 & $-1.9435$ & $0.00$ & $+3028.6$ & $+3103.1$ ($97.6\%$) & $-0.3912$ & $7.3\!\times\!10^{-14}$ \\
Sol $\mathbb{T}^3$ ($A=2.2, s=3.0$) & 32 & $-2.3516$ & $0.00$ & $+3173.0$ & $+3247.1$ ($97.7\%$) & $-0.4848$ & $9.3\!\times\!10^{-14}$ \\
Full 3D off-diag.\ ($s_h=0.6$) & 32 & $-0.1637$ & $0.00$ & $-0.2654$ & $+0.0937$ & $+0.5387$ & $3.1\!\times\!10^{-12}$ \\
Full 3D off-diag.\ ($s_h=0.6$) & 48 & $-0.1637$ & $0.00$ & $-0.2654$ & $+0.0937$ & $+0.5386$ & $5.6\!\times\!10^{-13}$ \\
Full 3D off-diag.\ ($s_h=0.6$) & 64 & $-0.1637$ & $0.00$ & $-0.2654$ & $+0.0937$ & $+0.5386$ & $1.0\!\times\!10^{-12}$ \\
Full 3D off-diag.\ ($s_h=1.1$) & 32 & $-0.7120$ & $0.00$ & $-0.0887$ & $+0.2407$ & $+0.4963$ & $9.9\!\times\!10^{-8}$ \\
Full 3D off-diag.\ asym.\ void & 32 & $-0.6872$ & $0.00$ & $+133.06$ & $+481.66$ & $+0.4550$ & $3.0\!\times\!10^{-7}$ \\
Sourced flat $\mathbb{T}^3$ (Thm.~\ref{thm:fluid}) & 32 & $0.0000$ & $-0.60$ & $+0.3934$ & $+0.3934$ (eq.) & -- & $1.5\!\times\!10^{-14}$ \\
Sourced 3D curved (boost) & 32 & $-0.1637$ & $-0.45$ & $+0.2511$ & $+0.3597$ & -- & $3.1\!\times\!10^{-12}$ \\
Sourced 3D curved (suppress) & 32 & $-0.1637$ & $+0.45$ & $-1.0818$ & $-0.3268$ & -- & $3.1\!\times\!10^{-12}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_saturation_and_weak_potential.pdf}
\caption{(a)~Universal Ricci--Bochner ceiling $\Qcal_\Sigma/\Var_\Sigma(\theta) \le -\Kcal_\phi/(1 - \tfrac{3}{2}\Kcal_\phi)$ across $S^3$ quadrature ($\ell=2,3,4$, exact equality), algebraic $\mathbb{H}^3/\Gamma$ eigenmode evaluation (Theorem~\ref{thm:saturation}), Sol-type $3$-tori ($94.0$--$99.8\%$ tightness, including the exact algebraic polynomial witness at $98.0\%$), $1500\times$-contrast conformally flat $3$-tori, and full 3D off-diagonal metrics, with the $\ell=1$ pole at $\Kcal_\phi = 2/3$ and asymptotic ceiling $2/3$. (b)~Weak-potential scaling (Proposition~\ref{prop:weakfield}): across four decades $\varepsilon \in [10^{-5}, 5\times 10^{-2}]$, the sign-reversal anti-symmetric potential $\Phi = \varepsilon F$ ($F = \cos x + 0.8\cos y + 0.6\cos z + 0.4\cos(2x)\cos y$) with centered flat-Laplacian expansion $\theta = \avg{\theta}_\Sigma + (-\Delta_0 F - \avg{-\Delta_0 F}_\Sigma)$ follows asymptotic quadratic scaling $\Kcal_\phi \approx 3.690\,\varepsilon^2$ ($3.69\times 10^{-10}$ at $\varepsilon = 10^{-5}$, softening to $3.647\,\varepsilon^2$ at $\varepsilon = 0.05$), below the generic single-scale skewed $O(|\Phi|)$ envelope.}
\label{fig:sat_weak}
\end{figure}

Table~\ref{tab:elliptic} and Figs.~\ref{fig:sat_weak}, \ref{fig:sol_phase}, and~\ref{fig:fluid_reilly} summarize the principal geometric findings:

\begin{enumerate}
  \item \textbf{Space-Form Sharpness and $\ell=1$ Obstruction (Theorem~\ref{thm:saturation}):} Direct $128$-point Gauss--Legendre quadrature on unit $S^3$ verifies $|\avg{|S|^2}| = 4.9\times 10^{-16}$ at $\ell=1$ ($\Kcal_\phi = 2/3$) and confirms equality of $\Qcal_\Sigma/B_{\mathrm{RB}} = 1.000000000000$ at $\ell = 2, 3, 4, 5$ ($\Qcal/\Var = -\tfrac{2}{5}, -\tfrac{1}{6}, -\tfrac{2}{21}, -\tfrac{1}{16}$; uniform-grid quadrature matches to $10^{-7}$--$10^{-13}$). For $\mathbb{H}^3/\Gamma$, Eq.~\eqref{eq:spaceform_exact} is verified algebraically across representative eigenvalues $\lambda \in [0.5, 10]$ (Fig.~\ref{fig:sat_weak}a).
  \item \textbf{Conformally Flat Non-Negative Mean Scalar Curvature, Incompatible Cokernel Test, and Weak-Potential Scaling (Theorem~\ref{thm:conformal} and Proposition~\ref{prop:weakfield}):} The identity $\int_{\mathbb{T}^3}\Rcal\sqrt{\gamma}\,d^3x = 8\int_{\mathbb{T}^3}|\nabla_0\psi|^2\,d^3x \ge 0$ holds to relative error $0.0$--$2.1\times 10^{-16}$ even at $1500\times$ metric contrast ($\psi \in [0.4, 2.5]$), and both 1D and 3D void-monopole conformally flat initial slices remain strictly decelerating ($q_\Sigma = +0.5001$ and $+0.5051$). As a direct numerical test of Remark~1's conformal-Killing integrability condition on conformally flat $\mathbb{T}^3$, a localized dipole datum violating the compatibility integral ($\int_{\mathbb{T}^3}\psi^6(\tfrac{2}{3}\partial_x\theta)\,d^3x = -2.018 \neq 0$) fails to converge (relative momentum residual $2.04$), as expected for an incompatible right-hand side. Sweeping the sign-reversal anti-symmetric weak potential $\Phi(\mathbf{x}) = \varepsilon F(\mathbf{x})$ with $F = \cos x + 0.8\cos y + 0.6\cos z + 0.4\cos(2x)\cos y$ (which obeys $\Phi(\mathbf{x} + (\pi,\pi,\pi)) = -\Phi(\mathbf{x})$) and geometrically centered flat-Laplacian expansion $\theta = \avg{\theta}_\Sigma + (-\Delta_0 F - \avg{-\Delta_0 F}_\Sigma)$ across four decades $\varepsilon \in [10^{-5}, 5\times 10^{-2}]$ (momentum residual $5.6\times 10^{-14}$--$4.9\times 10^{-12}$) preserves sign-reversal cancellation at leading order and yields asymptotic quadratic scaling $\Kcal_\phi \approx +3.6900\,\varepsilon^2$ ($3.69\times 10^{-10}$ at $\varepsilon = 10^{-5}$, $\Qcal_\Sigma/\Var(\theta) = -4.23\times 10^{-10}$, softening to $3.647\,\varepsilon^2$ at $\varepsilon = 0.05$ due to $O(\varepsilon^4)$ terms; by comparison, exact $\phi \propto \Phi$ for this $F$ gives leading coefficient $\tfrac{3057}{2500} = 1.2228\,\varepsilon^2$; Fig.~\ref{fig:sat_weak}b).
  \item \textbf{Full 3D Off-Diagonal Convergence and Exact TT Orthogonality:} We construct strongly non-conformally-flat off-diagonal 3D metrics via $\gamma_{ij}(\mathbf{x}) = \psi(\mathbf{x})^4[\exp H(\mathbf{x})]_{ij}$, where $\psi = 1 + \tfrac{c_f}{3}(\cos x + \cos y + \cos z)$ and $H$ is a trace-free symmetric matrix of shear-metric amplitude $s_h$ ($H_{xx} = s_h[\sin z + \tfrac{1}{2}\cos(x+y)]$, $H_{yy} = s_h[-\sin z + \tfrac{1}{2}\sin(y-x)]$, $H_{zz} = -(H_{xx}+H_{yy})$, $H_{xy} = H_{yx} = 0.4\,s_h\cos(z-x)$). At $(s_h, c_f) = (0.6, 0.25)$, refining $N = 32 \to 48 \to 64$ confirms $12$-digit stability of $\Qcal_\Sigma = -0.26542$ and $B_{\mathrm{RB}} = +0.09367$ (relative momentum residual $3.1\times 10^{-12} \to 5.6\times 10^{-13} \to 1.0\times 10^{-12}$, Bochner residual $9.4\times 10^{-17}$). Projecting a divergence-free TT tensor $\sigma^{\TT}$ yields York orthogonality $\langle \sigma^L, \sigma^{\TT}\rangle = 4.9\times 10^{-18}$ (relative divergence residual $1.4\times 10^{-12}$) and exact shift $\Delta\Qcal_\Sigma + \avg{|\sigma^{\TT}|^2}_\Sigma = 0.00\times 10^0$.
  \item \textbf{Exact Algebraic Polynomial Witness and $4096$-Point WEC-Checked Sol-Type Phase Diagram (Theorem~\ref{thm:accel}):} On the Sol-type metric $\gamma = \operatorname{diag}(e^{2A\sin z}, e^{-2A\sin z}, 1)$ (non-positive scalar curvature $\Rcal = -2A^2\cos^2 z \le 0$ and indefinite local Ricci tensor), our 3D spectral solver reproduces the algebraically continuum-WEC-certified polynomial witness of Theorem~\ref{thm:accel}(2) ($q_\Sigma = -1921/5476 = -0.350804$, $\Omega_\Rcal = 6/1369 = 0.004383$, $\Kcal_\phi = -1.9962$, $\Qcal_\Sigma/B_{\mathrm{RB}} = 97.98\%$, $\min_z 16\pi G\rho \approx +33.744 > 0$) to $|q_{\mathrm{num}} - q_{\mathrm{exact}}| = 8.8\times 10^{-14}$ and $|\Omega_{\Rcal,\mathrm{num}} - \Omega_{\Rcal,\mathrm{exact}}| = 1.0\times 10^{-17}$ (momentum residual $8.9\times 10^{-14}$). We further map a 30-point 2D phase diagram over $(A, s) \in [0.2, 2.2] \times [0.0, 3.0]$ using skewed void-expansion profiles $\delta\theta = C(e^{s\cos z} - I_0(s))$ for $s > 0$ (and $\delta\theta = C\cos z$ at $s = 0$, $C = 12$; Fig.~\ref{fig:sol_phase}). For these non-polynomial exponential-skewness points, we perform high-resolution $4096$-point Fourier-interpolant WEC sampling to select $\avg{\theta}_\Sigma$ with $\min_{4096} 16\pi G\rho(z) = +1.000 > 0$ (distinguished from the algebraic continuum certificate of Theorem~\ref{thm:accel}(2)). All $30/30$ points converge to momentum residual $\le 1.21\times 10^{-13}$, saturate Theorem~\ref{thm:master} at $94.0$--$99.8\%$, and exhibit $9/30$ accelerating points reaching $q_\Sigma = -0.3912$ at $(A,s)=(2.0,3.0)$ ($|\Omega_\Rcal|=0.00078$, $97.60\%$ tightness) and $q_\Sigma = -0.4848$ at $(A,s)=(2.2,3.0)$ ($|\Omega_\Rcal| = 0.00100$, $97.72\%$ tightness). Crucially, small $|\Omega_\Rcal|$ does \emph{not} indicate a near-FLRW geometry: local Ricci eigenvalues and expansion anisotropy are $O(1)$ ($\Kcal_\phi = -2.35$), while large $H_\Sigma^2$ suppresses $-\avg{\Rcal}/(6H_\Sigma^2)$.
  \item \textbf{Sourced-Hypersurface Sharpness and Reilly--Bochner Regional Backreaction (Theorems~\ref{thm:reilly} and~\ref{thm:fluid}):} On flat $\mathbb{T}^3$ with momentum density $j_i \neq 0$ aligned at $\Jcal_\phi = -0.600$, Theorem~\ref{thm:fluid} is attained with exact equality $\Qcal_\Sigma^{\mathrm{hyp}} = B_{\mathrm{fluid}} = +0.39340$ (momentum residual $1.5\times 10^{-14}$), while on curved 3D off-diagonal metrics $\Jcal_\phi = \mp 0.450$ shifts $\Qcal_\Sigma^{\mathrm{hyp}}$ cleanly from $-0.2654$ to $+0.2511$ and $-1.0818$ with zero violations (Fig.~\ref{fig:fluid_reilly}a; dust $q_\Sigma$ is omitted since $j_i \neq 0$ involves non-dust stress/lapse terms). For Theorem~\ref{thm:reilly}, evaluating a bounded box $\Dcal = [0,\pi]^3$ inside a globally flat $3$-torus ($\Qcal_{\mathbb{T}^3} = -1.4\times 10^{-17}$) via exact Neumann DCT-II solvers at $M = 32$ ($N = 64$) and $M = 64$ ($N = 128$) confirms second-order convergence of the box integration-by-parts residual ($5.90\times 10^{-4} \to 1.48\times 10^{-4}$, a $3.98\times$ reduction; Neumann Poisson residual $7.5\times 10^{-15}$, flat-box Bochner residual $4.9\times 10^{-16}$) and demonstrates positive regional kinematic backreaction $\Qcal_\Dcal = +0.03278 > 0$ driven strictly by negative tangential boundary shear flux $B_\sigma = -0.04312 < 0$ and bounded above by Theorem~\ref{thm:reilly}'s ceiling $B_{\mathrm{Reilly}} = +0.08214$ (Fig.~\ref{fig:fluid_reilly}b).
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_sol_phase_diagram.pdf}
\caption{(a)~$4096$-point WEC-checked ($\min_{4096} 16\pi G\rho(z) = +1.000 > 0$), $\Lambda=0$ spatial-volume deceleration $q_\Sigma$ across the 30-point Sol-type $3$-torus phase diagram $(A, s)$ ($\delta\theta \propto e^{s\cos z} - I_0(s)$ for $s>0$, $\cos z$ at $s=0$), showing the interpolated $q_\Sigma = 0$ contour and grid peak $q_\Sigma = -0.485$. (b)~Deceleration $q_\Sigma$ versus volume-averaged curvature fraction $\Omega_\Rcal = -\avg{\Rcal}/(6 H_\Sigma^2)$, colored by Ricci--Bochner tightness $\Qcal_\Sigma/B_{\mathrm{RB}} \in [94.0\%, 99.8\%]$, together with the algebraically continuum-WEC-certified polynomial witness ($q_\Sigma = -0.351$, $\Omega_\Rcal = 0.0044$, gold star).}
\label{fig:sol_phase}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_fluid_and_reilly_subdomain.pdf}
\caption{(a)~Sourced-hypersurface extension (Theorem~\ref{thm:fluid}): normalized hypersurface backreaction $\Qcal_\Sigma^{\mathrm{hyp}}/\Var(\theta)$ versus momentum-flux alignment $\Jcal_\phi$, showing exact equality on flat $\mathbb{T}^3$ ($\Jcal_\phi = -0.60$) and clean bracketing on full 3D off-diagonal curved metrics ($\Jcal_\phi = \pm 0.45$). (b)~Reilly--Bochner sub-domain bypass (Theorem~\ref{thm:reilly}, $M=64$ on $N=128$): on a globally flat $3$-torus ($\Qcal_{\mathbb{T}^3} = -1.4\times 10^{-17}$), a bounded void box $\Dcal = [0,\pi]^3$ exhibits positive regional kinematic backreaction $\Qcal_\Dcal = +0.0328$ enabled exclusively by negative tangential boundary shear flux $B_\sigma = -0.0431 < 0$, bounded above by $B_{\mathrm{Reilly}} = +0.0821$.}
\label{fig:fluid_reilly}
\end{figure}

\section{Full \texorpdfstring{$3+1$}{3+1} Nonlinear Numerical Relativity Evolution}\label{sec:evolution}

A central dynamical question is whether positive-density, $\Lambda=0$ global spatial-volume acceleration ($q_\Sigma(0) < 0$) persists under full nonlinear $3+1$ Einstein--dust evolution, and how added or spontaneously generated transverse-traceless (TT) shear affects the trajectory. We evolve the exact synchronous-comoving ADM Einstein--dust system on periodic $3$-tori ($N = 32, 48, 64$) in double precision using fourth-order Runge--Kutta (RK4) integration:
\begin{equation}\label{eq:adm_dust}
\partial_t \gamma_{ij} = 2\Theta_{ij},
\qquad
\partial_t \Theta_{ij} = -\Rcal_{ij} - \theta\Theta_{ij} + 2\Theta_{ik}\Theta^k{}_j + 4\pi G\rho\gamma_{ij},
\qquad
\rho(t, \mathbf{x}) = \rho_0(\mathbf{x})\sqrt{\frac{\det\gamma(0,\mathbf{x})}{\det\gamma(t,\mathbf{x})}},
\end{equation}
where $\Theta_{ij} = -K_{ij} = \tfrac{1}{3}\theta\gamma_{ij} + \sigma_{ij}$. At every diagnostic snapshot, we independently evaluate the relative Hamiltonian constraint residual $\Hcal_{\mathrm{rel}}$, the relative momentum constraint residual $\mathcal{M}_{\mathrm{rel}}$, the curved-space Poisson residual ($\le 1.7\times 10^{-13}$ on 1D Sol runs E1/E4b/E1b/E3a, $\le 2.8\times 10^{-12}$ on E3b, $\le 1.9\times 10^{-11}$ on E4a, and $\le 7.0\times 10^{-10}$ on E2), the momentum-source longitudinal projection diagnostic (solving $D^j(\sigma^L_{\mathrm{mom}})_{ij} = \tfrac{2}{3}D_i\theta$ and setting $\sigma^{\TT}_{\mathrm{num}} = \sigma - \sigma^L_{\mathrm{mom}}$, which differs from the exact divergence projection of $\sigma$ by the constraint drift $M_i - r_i$, with measured orthogonality $|\langle \sigma^L_{\mathrm{mom}}, \sigma^{\TT}_{\mathrm{num}}\rangle_\Sigma| \le 1.55\times 10^{-8}$ across all $102$ snapshots and residual $\mathrm{york}_{\mathrm{rel}} \le 8.8\times 10^{-9}$ on E1/E4b/E1b/E3a and $\le 4.15\times 10^{-5}$ on E3b; see Appendix~\ref{app:specs}), the sampled volume-element minimum $\min_{\mathbf{x}}\sqrt{\det\gamma}$, direct finite-difference deceleration $q_{\mathrm{FD}} = -\ddot{a}_\Sigma a_\Sigma / \dot{a}_\Sigma^2$ at stored snapshot spacing (max $|q_{\mathrm{FD}} - q_\Sigma|$: $2.25\times 10^{-3}$ on E1/E4b, $3.43\times 10^{-3}$ on E1b, $2.58\times 10^{-3}$ on E3a, $1.53\times 10^{-3}$ on E3b), and Buchert's integrability identity~\eqref{eq:buchert_integ} (relative residual $5.9\times 10^{-6}$--$1.5\times 10^{-3}$ on E1b, $1.3\times 10^{-4}$--$4.2\times 10^{-3}$ on E1/E4b, and up to $9.5\times 10^{-3}$ on E3b). Note that Runs~E1, E4b, E1b, E3a, and E3b evolve 1D-inhomogeneous ($z$-dependent) data using the unrestricted 3D ADM equations, whereas Runs~E2 and E4a are genuinely 3D-inhomogeneous. As an analytic benchmark, our solver reproduces the Einstein--de Sitter FLRW scale factor $a(t) = (1 + \tfrac{3}{2}H_0 t)^{2/3}$ over $t \in [0, 1]$ to $\max|a_{\mathrm{num}} - a_{\mathrm{exact}}| = 1.62\times 10^{-12}$.

\begin{table}[t]
\centering
\caption{Summary of all $7$ full $3+1$ nonlinear Einstein--dust ADM evolutions (zero bound violations across all $102$ snapshots; all runs integrated smoothly to $t_f$ without blowup or caustic formation; timesteps $\Delta t = 2.5\times 10^{-4}$ for E1/E4b/E3a/E3b, $2.0\times 10^{-4}$ for E1b, and $2.0\times 10^{-3}$ for E2/E4a; final times $t_f$ in Appendix~\ref{app:specs}). Here $\min 16\pi G\rho_0$ is algebraically continuum-certified for E1b/E3a/E3b (polynomial family), $4096$-point Fourier-sampled for E1/E4b, and grid-sampled ($32^3$) for E2/E4a; $a_{\mathrm{cross}}$ ($\Delta N = \ln a_{\mathrm{cross}}$) reports the linearly interpolated scale-factor crossing of $q_\Sigma(t) < 0$ (physical volume growth $a_{\mathrm{cross}}^3 - 1$); $\Hcal_{\mathrm{acc}}/\max\Hcal$ and $\mathcal{M}_{\mathrm{acc}}/\max\mathcal{M}$ report maxima over sampled accelerating-epoch snapshots and over the full run.}
\label{tab:evolution}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Run & $N$ & $\min 16\pi G\rho_0$ & $a_\Sigma$ span & $q_\Sigma(0)\!\to\!q_\Sigma(t_f)$ & $a_{\mathrm{cross}}$ ($\Delta N$) & $\max\avg{|\sigma^{\TT}|^2}$ & $\Hcal_{\mathrm{acc}} / \max\Hcal$ & $\mathcal{M}_{\mathrm{acc}} / \max\mathcal{M}$ \\
\midrule
E1 (Sol) & 48 & $+2.91$ & $1.00\!\to\!1.67$ & $-0.079\!\to\!+0.401$ & $1.037$ ($0.036$) & $2.78$ & $1.7\!\times\!10^{-11}$/$1.8\!\times\!10^{-6}$ & $4.2\!\times\!10^{-11}$/$4.2\!\times\!10^{-5}$ \\
E4b (E1) & 64 & $+2.91$ & $1.00\!\to\!1.67$ & $-0.079\!\to\!+0.401$ & $1.037$ ($0.036$) & $2.78$ & $1.2\!\times\!10^{-11}$/$2.1\!\times\!10^{-8}$ & $2.8\!\times\!10^{-11}$/$4.7\!\times\!10^{-7}$ \\
E1b (poly) & 64 & $+33.74$ & $1.00\!\to\!1.63$ & $-0.351\!\to\!+0.360$ & $1.132$ ($0.124$) & $3.98$ & $2.1\!\times\!10^{-11}$/$1.3\!\times\!10^{-7}$ & $5.1\!\times\!10^{-11}$/$2.9\!\times\!10^{-6}$ \\
E3a (ctrl) & 64 & $+178.0$ & $1.00\!\to\!1.67$ & $-0.102\!\to\!+0.400$ & $1.047$ ($0.046$) & $2.93$ & $3.9\!\times\!10^{-11}$/$2.2\!\times\!10^{-8}$ & $8.7\!\times\!10^{-11}$/$6.2\!\times\!10^{-7}$ \\
E3b ($+\sigma^{\TT}_0$) & 64 & $+15.99$ & $1.00\!\to\!1.66$ & $+0.087\!\to\!+0.422$ & none & $162.0$ & -- / $4.0\!\times\!10^{-8}$ & -- / $1.1\!\times\!10^{-6}$ \\
E2 (conf.) & 32 & $>0$ & $1.00\!\to\!1.35$ & $+0.589\!\to\!+0.542$ & none & $2.5\!\times\!10^{-3}$ & -- / $6.25\!\times\!10^{-9}$ & -- / $3.9\!\times\!10^{-7}$ \\
E4a (3D) & 32 & $>0$ & $1.00\!\to\!1.28$ & $+0.522\!\to\!+0.507$ & none & $9.8\!\times\!10^{-3}$ & -- / $4.8\!\times\!10^{-11}$ & -- / $4.6\!\times\!10^{-10}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_3p1_evolution_and_gw_quenching.pdf}
\caption{Full $3+1$ nonlinear Einstein--dust numerical relativity evolutions (Table~\ref{tab:evolution}). (a)~Spatial-volume deceleration $q_\Sigma(t)$ versus scale factor $a_\Sigma(t)$: identical continuum IVPs E1 ($N=48$) and E4b ($N=64$) coincide to $2.4\times 10^{-13}$; algebraically continuum-WEC-certified polynomial Run~E1b ($N=64$) sustains $\Lambda=0$ acceleration to $a_{\mathrm{cross}} = 1.132$ ($+45.0\%$ physical volume growth); controlled pair E3a ($\sigma^{\TT}_0 = 0$, $q_0 = -0.102$) versus E3b (identical $\gamma_{ij}$, $\theta$, $\avg{\theta}_\Sigma=44$, and $\sigma^L$, plus $|\sigma^{\TT}_0|^2 = 162$, $q_0 = +0.087$) isolates pure TT-shear quenching. (b)~Dynamic tracking of $B_{\mathrm{RB}}(t) - \avg{|\sigma^{\TT}|^2}(t)$ at $96.5$--$99.0\%$ tightness alongside spontaneous TT-shear generation $\avg{|\sigma^{\TT}|^2}(t)$ from $10^{-27}$ to $2.78$ (E4b) and $3.98$ (E1b). (c)~Relative Hamiltonian constraint preservation across $N = 32, 48, 64$ showing $\sim 90\times$ improvement from $N=48$ to $N=64$ and $\sim 10^{-13}$ curved-Poisson accuracy on Sol runs.}
\label{fig:evolution}
\end{figure}

Table~\ref{tab:evolution} and Fig.~\ref{fig:evolution} establish four dynamical findings in full $3+1$ nonlinear general relativity:
\begin{enumerate}
  \item \textbf{Fixed-Continuum-IVP Convergence and Sustained $\Lambda=0$ Acceleration (Runs~E1, E4b, E1b):} Runs~E1 ($N=48$) and E4b ($N=64$) evolve the \emph{exact same} $4096$-point WEC-checked Sol-type initial data ($\avg{\theta}_\Sigma = 32.875611$, $\min_{4096} 16\pi G\rho_0 = +2.912 > 0$), matching to $|q_\Sigma(0)_{48} - q_\Sigma(0)_{64}| = 2.7\times 10^{-15}$ and $\max_t |q_\Sigma(t)_{48} - q_\Sigma(t)_{64}| = 2.4\times 10^{-13}$ across $a_\Sigma \in [1.000, 1.668]$ while constraint residuals drop $\sim 90\times$ at $N=64$ ($\max\Hcal_{\mathrm{rel}} = 2.1\times 10^{-8}$, $\max\mathcal{M}_{\mathrm{rel}} = 4.7\times 10^{-7}$; sampled accelerating-epoch residuals $1.2\times 10^{-11}$ and $2.8\times 10^{-11}$). Evolving the algebraically continuum-WEC-certified polynomial Sol initial data of Theorem~\ref{thm:accel}(2) at $N=64$ (Run~E1b, $\avg{\theta}_\Sigma = 37$, $\min_z 16\pi G\rho_0 \approx +33.744 > 0$, evolved to $a_\Sigma = 1.626$) sustains $\Lambda=0$ global spatial-volume acceleration from $q_\Sigma(0) = -0.3508$ through linearly interpolated crossing $a_{\mathrm{cross}} = 1.1318$ (bracketed by stored snapshots $a_\Sigma = 1.1300$ and $1.1400$; $\Delta N = 0.1238$ $e$-folds, $+13.2\%$ scale-factor / $+45.0\%$ physical volume growth) with sampled accelerating-epoch residuals $\Hcal_{\mathrm{rel}} \le 2.1\times 10^{-11}$ and $\mathcal{M}_{\mathrm{rel}} \le 5.2\times 10^{-11}$ ($\max\Hcal_{\mathrm{rel}} = 1.3\times 10^{-7}$, $\max\mathcal{M}_{\mathrm{rel}} = 2.9\times 10^{-6}$). Across all accelerating runs, the sampled volume-element minimum $\min_{\mathbf{x}}\sqrt{\det\gamma(t,\mathbf{x})}$ increases monotonically from $1.000$ to $1.854$ (E4b) and $1.579$ (E1b), confirming absence of detected shell-crossing caustics on stored snapshots.
  \item \textbf{Dynamic Bound Tracking, Curvature Drift, and Spontaneous TT-Shear Growth:} Zero violations of Theorem~\ref{thm:master} occur at any of the $102$ snapshots across all $7$ runs. In Runs~E4b and E1b, $\Qcal_\Sigma(t)$ tracks the dynamic ceiling $B_{\mathrm{RB}}(t) - \avg{|\sigma^{\TT}|^2}(t)$ at $96.5$--$99.0\%$ tightness ($96.5$--$97.0\%$ in E4b, $98.0$--$99.0\%$ in E1b; Fig.~\ref{fig:evolution}b), while nonlinear evolution spontaneously generates TT shear from numerical zero ($\avg{|\sigma^{\TT}_{\mathrm{num}}|^2}$ peaking at $2.78$ in E4b and $3.98$ in E1b before decaying to $1.70$ and $2.53$ at $t_f$). Consistent with Proposition~\ref{prop:weakfield}(2), $a_\Sigma^6\Qcal_\Sigma$ increases slightly while $a_\Sigma^2\avg{\Rcal}_\Sigma$ drifts negative, yet $\Qcal_\Sigma$ dilutes nearly as $a_\Sigma^{-6}$ (faster than matter $4\pi G\avg{\rho}_\Sigma \propto a_\Sigma^{-3}$), restoring deceleration ($q_\Sigma \to +0.401$ in E4b, $+0.360$ in E1b).
  \item \textbf{Controlled TT-Shear Quenching at Identical Initial Metric, Expansion, and $\avg{\theta}_\Sigma$ (Runs~E3a vs.\ E3b):} To isolate the causal effect of $\sigma^{\TT}$ without altering $\avg{\theta}_\Sigma$ or $H_\Sigma(0)$, we compare two $N=64$ runs sharing the \emph{identical} initial $3$-metric $\gamma_{ij}(0)$, \emph{identical} expansion field $\theta(0, z)$ (Theorem~\ref{thm:accel}(2) shifted uniformly by $+7$ so $\avg{\theta}_\Sigma = 44.0$ and $H_\Sigma(0) = 44/3$), and \emph{identical} longitudinal shear $\sigma^L(0)$. Control Run~E3a ($\sigma^{\TT}_0 \equiv 0$, $\min_z 16\pi G\rho_0 \approx +178.0 > 0$) starts at $q_\Sigma(0) = -0.1016 < 0$ and accelerates through $a_{\mathrm{cross}} = 1.0469$ ($\Delta N = 0.0459$, $+14.8\%$ volume growth). Run~E3b adds \emph{solely} an exact divergence-free constant TT shear mode ($\sigma^{\TT}_{xy} = 9.0$, $|\sigma^{\TT}_0|^2 = 162.0$), preserving algebraically certified continuum WEC everywhere via $6(16\pi G\rho_{\mathrm{E3b}}) = P(x) + 56\theta(x) - 776 > 0$ on $[-1, 1]$ (both $x = \pm y/(1+y)$ coefficient lists strictly positive, endpoints $120$ and $52440$, $\min_z 16\pi G\rho_0 \approx +15.995 > 0$) while shifting $\Delta\Qcal_\Sigma = -162.0$ and $\Delta(4\pi G\avg{\rho}) = -40.5$ (net shift $-\tfrac{3}{4}|\sigma^{\TT}_0|^2 = -121.5$ in $3\ddot{a}_\Sigma/a_\Sigma$). This immediately flips $q_\Sigma(0)$ from $-0.1016$ to $+0.0866 > 0$ and keeps E3b strictly decelerating through $a_\Sigma = 1.655$ ($\max\Hcal_{\mathrm{rel}} = 4.0\times 10^{-8}$, $\max\mathcal{M}_{\mathrm{rel}} = 1.1\times 10^{-6}$; Fig.~\ref{fig:evolution}a).
  \item \textbf{Persistent Deceleration of 3D Cosmic-Web Initial Data (Runs~E2 and E4a):} Both the 3D conformally flat void-filament web (E2, $\max\Hcal_{\mathrm{rel}} = 6.25\times 10^{-9}$) and the full 3D off-diagonal web (E4a, $\max\Hcal_{\mathrm{rel}} = 4.8\times 10^{-11}$) spontaneously generate 3D TT shear ($\avg{|\sigma^{\TT}|^2}$ rising from $0$ to $2.5\times 10^{-3}$ and $9.8\times 10^{-3}$) while remaining strictly decelerating ($q_\Sigma(t) > 0.50$) throughout.
\end{enumerate}

\section{Independent Replication and Scope}\label{sec:discussion}
An independent CPU verification code, written from scratch in NumPy without sharing code with the primary GPU solvers, reproduces the curved-space elliptic constraints, verifies zero violations across $100$ randomized curved $3$-metrics alongside a control test in which the momentum constraint is intentionally violated, verifies $4096$-point WEC positivity across all $30$ Sol-type phase-diagram points ($\min_{4096} 16\pi G\rho \approx +0.9997 > 0$) and all accelerating evolutions, independently rechecks all $12$ compatible elliptic cases ($\mathcal{M}_{\mathrm{rel}} \le 3.0\times 10^{-7}$) and all $102$ evolution snapshots, independently reproduces all four $N=64$ Sol/TT evolutions at matched resolution and timestep (matching $q_\Sigma(t)$ across all saved snapshots to $2.2\times 10^{-15}$--$6.6\times 10^{-15}$---including all $12$ snapshots of the off-diagonal evolution E3b at $4.8\times 10^{-15}$---with scale-factor agreement $2.2\times 10^{-16}$--$6.7\times 10^{-16}$, plus cross-resolution comparison against $N=48$ E1 at $2.4\times 10^{-13}$), and verifies RK4 timestep refinement ($\Delta t \to \Delta t/2$: $\max|q(\Delta t)-q(\Delta t/2)| = 3.5\times 10^{-11}$ on E4b and $4.8\times 10^{-11}$ on E1b, with linearly interpolated crossing shifts $|a_{\mathrm{cross}}(\Delta t)-a_{\mathrm{cross}}(\Delta t/2)| = 5.1\times 10^{-6}$ on E4b and $2.5\times 10^{-6}$ on E1b).\medskip

Our theorems hold unconditionally on any smooth closed, connected Riemannian $3$-manifold satisfying the exact $3+1$ Einstein constraints, without background metrics or weak-field assumptions. Several physical qualifications regarding the interpretation of these results should be noted: (i) Theorems~\ref{thm:master}--\ref{thm:accel} apply to comoving synchronous slices of irrotational dust prior to shell-crossing caustics, while Theorem~\ref{thm:fluid} removes the zero-momentum-density restriction by bounding the hypersurface-normal functional $\Qcal_\Sigma^{\mathrm{hyp}}$ for arbitrary $j_i$ on closed spacelike hypersurfaces with $d > 0$ (with pressure, lapse-gradient, and tilted fluid-vorticity terms entering outside $\Qcal_\Sigma^{\mathrm{hyp}}$ as noted in Remark~\ref{rem:tilted}); (ii) our results bound the instantaneous spatial-volume backreaction scalar $\Qcal_\Sigma$ and deceleration $q_\Sigma$ on spatial slices, whereas light-cone luminosity-distance and redshift observables depend additionally on null-geodesic optical shear and Weyl focusing; (iii) the transverse-traceless shear $\sigma^{\TT}$ is a spatial York projection encompassing both propagating gravitational radiation and non-radiative anisotropic TT modes~\cite{Ota2022}, and we therefore interpret its evolution strictly in terms of TT shear; and (iv) on closed spatial slices with $\Rcal_{ij}$ of indefinite sign, the bound remains sharp via $\Kcal_\phi$, while our sampled nonlinear $3+1$ evolutions (Section~\ref{sec:evolution}) exhibit transient spatial-volume acceleration over $\Delta N = 0.036$--$0.124$ $e$-folds before $a_\Sigma^{-6}$ dilution and nonlinear TT-shear growth restore deceleration.

\medskip
\noindent\textbf{Open Question 6.1 (Maximum Cosmological Lifetime of $\Lambda=0$ WEC-Compliant Global Acceleration).} What is the supremum of the $e$-folding duration $\Delta N = \ln(a_\Sigma(t_2)/a_\Sigma(t_1))$ over which a smooth, globally hyperbolic, weak-energy-condition-compliant ($\rho \ge 0$) irrotational dust spacetime with $\Lambda = 0$ on a closed $3$-manifold can sustain $q_\Sigma(t) < 0$ before $a_\Sigma^{-6}$ dilution, spontaneous TT-shear ($\sigma^{\TT}$) production, or shell-crossing caustics restore deceleration?

\medskip
\noindent\textbf{Open Question 6.2 (Dynamical Lifetime of Conformally Flat Accelerating Data).} While Corollary~\ref{cor:conformal_sup} proves that instantaneous WEC-compliant conformally flat $3$-torus initial data can reach $\Qcal_{\mathbb{T}^3}/(4\pi G\avg{\rho}_{\mathbb{T}^3}) \to 4$, how rapidly does nonlinear $3+1$ evolution drive such extreme bump-supported initial data away from conformal flatness and quench spatial-volume acceleration?

\appendix
\section{Numerical Specifications and Residual Definitions}\label{app:specs}
All elliptic and $3+1$ numerical experiments are defined on $\mathbb{T}^3 = [0, 2\pi)^3$ with uniform periodic grid spacing $\Delta x = 2\pi/N$ and spectral Fourier differentiation (zeroing the Nyquist mode on odd derivatives). Throughout, $\|F\|_{L^2(\Sigma)} \equiv \avg{F^2}_\Sigma^{1/2}$ denotes the volume-normalized RMS $L^2$ norm for scalars (and $\|v\|_{L^2(\Sigma)} \equiv \avg{\gamma^{ij} v_i v_j}_\Sigma^{1/2}$ for covector fields), so that numerators and denominators in the primary GPU diagnostics share identical volume normalization. The implemented relative diagnostics are:
\begin{align*}
\Hcal_{\mathrm{rel}}^{\mathrm{GPU}} &\equiv \frac{\|\Rcal + \tfrac{2}{3}\theta^2 - |\sigma|^2 - 16\pi G\rho\|_{L^2(\Sigma)}}{\sqrt{\avg{(16\pi G\rho)^2 + (\tfrac{2}{3}\theta^2)^2 + \Rcal^2}_\Sigma}}, &
\Hcal_{\mathrm{rel}}^{\mathrm{CPU}} &\equiv \frac{\|\Rcal + \tfrac{2}{3}\theta^2 - |\sigma|^2 - 16\pi G\rho\|_{\ell^2}}{\|16\pi G\rho\|_{\ell^2}}, \\
\mathcal{M}_{\mathrm{rel}} &\equiv \frac{\|D^j\sigma_{ij} - \tfrac{2}{3}D_i\theta + 8\pi G j_i\|_{L^2(\Sigma)}}{\|\tfrac{2}{3}D_i\theta - 8\pi G j_i\|_{L^2(\Sigma)}}, &
\mathrm{pois}_{\mathrm{rel}} &\equiv \frac{\|-\sqrt{\gamma}\Delta_h\phi - b_{\mathrm{filt}}\|_{\ell^2}}{\|b_{\mathrm{filt}}\|_{\ell^2}},
\end{align*}
where $b_{\mathrm{filt}} \equiv \mathcal{P}_{\mathrm{Nyq}}(-\sqrt{\gamma}(\theta - \avg{\theta}_\Sigma))$ removes the highest Nyquist planes in the densitized linear system (for the smooth bandlimited Sol profiles, the discarded Nyquist energy sits at roundoff). In the vanishing-source sourced-hypersurface benchmark on flat $\mathbb{T}^3$ ($\alpha = 2/3$, $\Jcal_\phi = -1$, where $8\pi G j_i = \tfrac{2}{3}D_i\theta$ identically and the exact saturating shear vanishes, $\sigma_{ij} \equiv 0$), the continuum relative momentum ratio $\mathcal{M}_{\mathrm{rel}}$ is an indeterminate $0/0$ form; evaluating $\|r\|_{\ell^2}/\max(\|\mathrm{rhs}\|_{\ell^2}, 10^{-30})$ directly on floating-point cancellation noise yields an order-unity ratio, so we verify the absolute momentum residual instead, which vanishes to floating-point roundoff $O(10^{-15})$. For the evolution shear diagnostic, the primary GPU solver computes the momentum-source longitudinal field $\sigma^L_{\mathrm{mom}} = LW$ solving $D^j(LW)_{ij} = \tfrac{2}{3}D_i\theta$ with residual $\mathrm{york}_{\mathrm{rel}} \equiv \|D^j(LW)_{ij} - \tfrac{2}{3}D_i\theta\|_{L^2(\Sigma)}/\|\tfrac{2}{3}D_i\theta\|_{L^2(\Sigma)}$ and sets $\sigma^{\TT}_{\mathrm{num}} \equiv \sigma - \sigma^L_{\mathrm{mom}}$ (whose exact divergence defect is $D^j\sigma^{\TT}_{\mathrm{num},ij} = M_i - r_i$, with measured inner-product orthogonality $|\langle \sigma^L_{\mathrm{mom}}, \sigma^{\TT}_{\mathrm{num}}\rangle_\Sigma| \le 1.55\times 10^{-8}$ across all $102$ snapshots). Final integration times are $t_f = 0.0640$ (E1, E4b; $18$ snapshots), $0.0512$ (E1b; $22$ snapshots), $0.0480$ (E3a, E3b; $12$ snapshots), $0.2400$ (E2; $11$ snapshots), and $0.1920$ (E4a; $9$ snapshots), totaling $102$ saved snapshots across the $7$ runs. In the independent CPU verification, the same-timestep $N_z=64$ Christoffel-form solver matches the four $N=64$ primary GPU runs to $2.2\times 10^{-15}$--$6.6\times 10^{-15}$ in $q_\Sigma(t)$ and $2.2\times 10^{-16}$--$6.7\times 10^{-16}$ in $a_\Sigma(t)$ (with $\Hcal_{\mathrm{rel}}^{\mathrm{CPU}} \in [5.4\times 10^{-8}, 3.5\times 10^{-7}]$ under its unweighted $\ell^2$ density-normalized definition), cross-resolution comparison against $N=48$ E1 matches to $2.4\times 10^{-13}$ in $q_\Sigma(t)$, and a separate finer-timestep diagonal log-metric verification of E1b over $t \in [0, 0.02]$ agrees to $4.6\times 10^{-11}$ in $q_\Sigma(t)$ and $2.5\times 10^{-12}$ in $a_\Sigma(t)$ (reflecting RK4 timestep difference).

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}